\documentclass[11pt]{amsart}

\usepackage{amsmath, amsfonts, amssymb,amsthm}
\usepackage{amstext}
\usepackage{mathrsfs}
\usepackage{float,epsf,subfigure}
\usepackage[all,cmtip]{xy}
\usepackage{hyperref}
\usepackage{algorithm}
\usepackage{algorithmic}
\usepackage{mathtools}
\usepackage{float}
\usepackage{bm}

\makeatletter
\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}
\makeatother

\newtheorem{theorem}{Theorem}[section]

\newtheorem{cor}[theorem]{Corollary}
\newtheorem{def-thm}[theorem]{Definition-Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem*{con1}{Yang's conjecture}

\newtheorem*{tha}{Theorem A}

\newtheorem{question}{Question}

\theoremstyle{plain}
\theoremstyle{definition}

\def\CC{\mathbb C}
\def\RR{\mathbb R}

\def\N{\mathbb N}
\def\ZZ{\mathbb Z}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\step}[1]{%
  \par\medskip\noindent\textbf{#1}\enspace\ignorespaces}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\begin{document}

\title[ ]
{A Finiteness Theorem for Meromorphic Solutions of Differential Monomial Equations}
\date{}
\author[ ] {D.H. Zhao, J. Zhang, S.S. Yang and L.W. Liao}
\thanks{Email:donghaizhao2021@163.com}
\keywords{Differential monomials, meromorphic function, entire function, finiteness of solutions, Nevanlinna theory, Yang's periodicity conjecture.}

\subjclass[2020]{34M05, 30D35, 34M15}

\begin{abstract}
Let \(H\not\equiv0\) be meromorphic in \(\CC\). Let \(k\ge1\) and
let \(n_0,\ldots,n_k\) be nonnegative integers with \(n_0n_k>0\).
We prove that the differential equation
\[
 f^{n_0}(f')^{n_1}\cdots(f^{(k)})^{n_k}=H(z)
\]
has only finitely many meromorphic solutions in \(\CC\).
For entire \(H\), this answers a question of Gundersen, L\"u, Ng
and Yang. We also obtain a generalization of Yang's periodicity
conjecture.
\end{abstract}

\maketitle
\thispagestyle{empty}

\section{Introduction}
Titchmarsh \cite{Titchmarsh} considered the differential equation
$$ ff''=-\sin^2 z,$$
and showed that any real entire solution $f$ of finite order must be of the form $f(z)=\pm\sin z$. Li, L\"u and Yang \cite{LLY} established a more general result. They proved that if the equation
$$ff''=p(z)\sin^2 z,$$
where $p\not\equiv0$ is a polynomial with real coefficients and only real zeros, admits an entire solution, then $p$ must be a constant and $f(z)=a\sin z$, where $a^2=-p$.
\par Zhang and Yi \cite{ZY} studied a class of differential equations arising from trigonometric identities. In particular,
they proved that the differential equation
$$ff'=\frac12\sin 2z$$
has exactly the following four entire solutions
$$ f(z)=\pm\sin z \qquad\text{and}\qquad f(z)=\pm i\cos z.$$

\par The above results naturally lead to the study of differential equations of the form
$$ ff^{(k)}=H(z).$$
More generally, Gundersen, L\"u, Ng and Yang \cite{GLNY} considered the differential equation
\begin{equation}\label{eq:main}
 f^{n_0}(f')^{n_1}\cdots(f^{(k)})^{n_k}=H(z),
\end{equation}
where $H\not\equiv0$ is entire, $k\geq1$, and $n_0,\ldots,n_k$ are nonnegative integers with $n_0n_k>0$. They obtained the following result.

\begin{tha}[{\cite[Theorem~3]{GLNY}}]
If \(f\) is an entire solution of a monomial differential
equation \eqref{eq:main}, then we have
\begin{equation}\label{eq:growth}
 \frac{1}{q}T(r,H)+S(r,f)
 \le T(r,f)
 \le \frac{1}{n_0}T(r,H)+S(r,f),
\end{equation}
where \(q=n_0+n_1+\cdots+n_k\). Hence, \(\rho(f)=\rho(H)\).
\end{tha}
It follows from Theorem A that if $H$ is a polynomial, then \eqref{eq:main} admits only finitely many entire solutions. Indeed, every such solution $f$ is a polynomial divisor of $H$, and $cf$ is also a solution if and only if \(c^q=1\).

\par Then Gundersen, L\"u, Ng and Yang posed the following question.
\begin{question}[{\cite[p.~15, Question~1]{GLNY}}]
Does there exist an equation of the form \eqref{eq:main}
that possesses an infinite number of distinct entire solutions?
\end{question}

We give a negative answer to this question. In fact, we allow
both \(H\) and the solutions to be meromorphic in \(\CC\).

\begin{theorem}\label{thm:main}
Let \(H\not\equiv0\) be meromorphic in \(\CC\). Let \(k\ge1\) and
let \(n_0,\ldots,n_k\) be nonnegative integers with \(n_0n_k>0\).
Then equation \eqref{eq:main} has only finitely many distinct
meromorphic solutions in \(\CC\).
\end{theorem}

We now turn to the following periodicity conjecture of C.C. Yang, which also appeared as Conjecture 1 in \cite{GLNY}.

\begin{con1}
Let $f$ be a transcendental entire function and let $k$ be a positive integer. If $ff^{(k)}$ is periodic, then $f$ is periodic.
\end{con1}

Suppose that \(H\) in \eqref{eq:main} has period \(c\ne0\). If $f$ is a meromorphic solution of \eqref{eq:main}, then $f(z+jc)$ is also a meromorphic solution for every integer $j$. It follows from Theorem 1.1 that $f$ is periodic. We thus obtain the following generalization of Yang's conjecture.

\begin{cor}\label{cor:yang}
Let \(f\) be a transcendental meromorphic function in \(\CC\), and let
$k\ge1$ and $n_0,\ldots,n_k\geq0$ be integers with
$n_0n_k>0$. If the differential monomial
\[
 f^{n_0}(f')^{n_1}\cdots\bigl(f^{(k)}\bigr)^{n_k}
\]
has period \(c\ne0\), then \(f\) is periodic.
\end{cor}

We use the standard notation of Nevanlinna theory \cite{Hayman,Laine}.

\section{Lemmas}\label{sec:lemmas}

We retain the notation and equation numbers of the sources.
We use Jensen's formula and the first main theorem
\cite[Proposition~2.1.7 and Theorem~2.1.10]{Laine}.

\begin{lemma}[{\cite[p.~26, Theorem~2.2.3]{Laine}}]\label{lem:rational}
A meromorphic function \(f\) is rational if and only if
\(T(r,f)=O(\log r)\).
\end{lemma}

It suffices to have this bound along a sequence tending to
infinity \cite[p.~118]{Hille}, since the convexity of \(T(r,f)\)
in \(\log r\) makes \((T(r,f)-T(1,f))/\log r\) nondecreasing
for \(r>1\).

As in \cite[p.~29]{Laine}, \(S(r,f)=o(T(r,f))\) outside a set
of finite linear measure.

\begin{lemma}[{\cite[pp.~36--37, Corollary~2.3.4]{Laine}}]\label{lem:log}
Let \(f\) be a transcendental meromorphic function and \(k\ge1\)
be an integer. Then
\[
 m\left(r,\frac{f^{(k)}}{f}\right)=S(r,f),
\]
and if \(f\) is of finite order of growth, then
\[
 m\left(r,\frac{f^{(k)}}{f}\right)=O(\log r).
\]
\end{lemma}

\begin{lemma}[{\cite[p.~37, Corollary~2.3.5]{Laine}}]\label{lem:deriv}
For any transcendental meromorphic function \(f\),
\[
 T(r,f')\le 2T(r,f)+S(r,f).
\]
\end{lemma}

If \(f\not\equiv0\) is rational, then \(f^{(k)}/f=O(z^{-k})\) as
\(z\to\infty\). Thus \(m(r,f^{(k)}/f)=O(1)\). Also,
\[
 \begin{aligned}
 m(r,f')&\leq m(r,f)+m(r,f'/f)=m(r,f)+O(1),\\
 N(r,f')&=N(r,f)+\overline N(r,f)\leq 2N(r,f).
 \end{aligned}
\]
Hence Lemmas~\ref{lem:log} and~\ref{lem:deriv} hold for rational
functions \(f\not\equiv0\) with \(O(1)\) in place of \(S(r,f)\).

We derive the special case of \cite[p.~21, Lemma~2.2]{Bergweiler}
needed below. For transcendental entire \(g\), put
\(\Phi(x)=\log M(e^x,g)\), \(a(x)=\Phi'_+(x)\) and
\(\alpha_g=a(\log R)\). By convexity and Cauchy's estimates,
the right derivative \(a(x)\) increases to infinity. Set
\[
 x_j=\inf\{x\ge0:a(x)\ge j^2\},\qquad
 E=\bigcup_{j\ge1}[x_j-j^{-3/2},x_j+j^{-3/2}].
\]
Then \(E\) has finite measure. For large \(x\notin E\), take
\(j\) with \(j^2\le a(x)<(j+1)^2\). For bounded real \(t\),
\(|t|/a(x)\le |t|/j^2<(j+1)^{-3/2}\) for large \(j\).
Thus the segment joining \(x\) and \(x+t/a(x)\) lies in
\((x_j,x_{j+1})\), where \(j^2\le a<(j+1)^2\). Hence
\[
 \Phi\left(x+\frac{t}{a(x)}\right)-\Phi(x)
 =t+O\left(\frac{|t|}{j}\right).
\]
With \(x=\log R\) this gives
\begin{equation}\label{eq:wv-limit}
 \frac{M(Re^{t/\alpha_g},g)}{M(R,g)}\longrightarrow e^t
\end{equation}
locally uniformly for real \(t\) as \(R\to\infty\) outside
\(\{e^x:x\in E\}\), a set of finite logarithmic measure.

For a proper ideal \(I\) of holomorphic germs at \(p\in\CC^n\),
Lempert writes \(\tau^*(I)=\sup_f\inf_{h\in I}\nu(h\circ f)/\nu(f)\),
where \(f:(\CC,0)\to(\CC^n,p)\) ranges over nonconstant holomorphic
curve germs and \(\nu(g)\) is the order of \(g-g(0)\) at \(0\).
The next statement precedes (3.1) in the original.

\begin{lemma}[{\cite[pp.~202--203]{Lempert}}]\label{lem:isolated}
By the Nullstellensatz \(\tau^*(I)\) is finite if and only if
the variety of \(I\) consists of the single point \(p\), and in
this case \(I\) contains some power of the maximal ideal
\(\mathfrak O\).
\end{lemma}

Thus an isolated common zero gives a finite-dimensional quotient.
If \(I\) contains the \(N\)-th power of the maximal ideal, the
monomials in \(z-p\) of degree less than \(N\) span the quotient.

\begin{lemma}[{\cite[p.~44, Theorem~2.2.4]{NW}}, Remmert]\label{lem:remmert}
Let \(\phi:X\to Y\) be a proper holomorphic map between complex
spaces, and let \(A\subset X\) be an analytic subset.
Then \(\phi(A)\) is an analytic subset of \(Y\) and
\mbox{\(\dim\phi(A)\leqq\dim A\)}.
\end{lemma}

A compact analytic subset of a domain in \(\CC^n\) is therefore
finite. Each coordinate projection on it is proper and has compact
analytic image in \(\CC\), hence finite image.

In the notation of \cite[pp.~287--288]{Laine}, \(\mathcal L\)
is a differential subfield of the field of meromorphic functions
on a domain \(G\subset\CC\), and \(y\) is meromorphic on \(G\).
The field \(\mathcal L(y,\infty)\) is generated over \(\mathcal L\)
by \(y\) and all its derivatives, and \(\operatorname{tr}\) denotes
transcendence degree.

\begin{lemma}[{\cite[p.~288, Lemma~14.2.1]{Laine}}]\label{lem:trdeg}
Let \(\mathcal L\) and \(y\) be given, and assume that
\(\{y,y',\ldots,y^{(m)}\}\) is algebraically dependent over
\(\mathcal L\) for some \(m\in\N\). Then
\[
 \operatorname{tr}(\mathcal L(y,\infty):\mathcal L)\le m.
 \tag{14.2.1}
\]
\end{lemma}

\begin{lemma}[{\cite[p.~5, Proposition~1.11]{HuYang}}]\label{lem:embedding}
Let \(\kappa\) be a field, \(K\) an algebraic extension of \(\kappa\),
and \(\sigma:\kappa\longrightarrow L\) an embedding of \(\kappa\)
into an algebraically closed field \(L\). Then there exists an
extension of \(\sigma\) to an embedding of \(K\) in \(L\).
If \(K\) is algebraically closed and \(L\) is algebraic over
\(\sigma(\kappa)\), then any such extension of \(\sigma\) is an
isomorphism of \(K\) onto \(L\).
\end{lemma}

We shall also need Zalcman's lemma. Here \(f^\sharp\) denotes the
spherical derivative of \(f\).

\begin{lemma}[{\cite[pp.~113--114, Theorem~4.1]{Steinmetz}}]\label{lem:zalc}
Suppose that the family \(\mathscr F\) of meromorphic functions is not
normal at some point \(z_0\) of the common domain of definition. Then
there exist sequences \(f_k\in\mathscr F\), \(z_k\to z_0\), and
\(\rho_k=1/f_k^\sharp(z_k)\to0\) such that the re-scaled sequence
\[
                   g_k(z)=f_k(z_k+\rho_k z)
\]
tends to some non-constant meromorphic function\newline
satisfying \(g^\sharp(z)\leq g^\sharp(0)=1\).
\end{lemma}

Finally, we recall the following estimate for the roots of a
polynomial.

\begin{lemma}[{\cite[p.~10, Lemma~1.3.2]{Laine}}]\label{lem:root}
Let \(P(z)=a_nz^n+a_{n-1}z^{n-1}+\cdots+a_0\) with \(a_n\ne0\)
be a polynomial. Then all zeros of \(P(z)\) lie in the disk \(D(0,r)\)
of radius
\[
              r\leq 1+\max_{0\leq k\leq n-1}(|a_k/a_n|).
              \tag{1.3.1}
\]
\end{lemma}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\begin{proof}
Suppose that \eqref{eq:main} has infinitely many distinct meromorphic
solutions. By a translation we may assume \(0<|H(0)|<\infty\).
Unless otherwise stated, the estimates hold as \(R\to\infty\)
outside a set of finite logarithmic measure. This set may depend
on the finitely many functions under consideration.

Write \(M[g]=\prod_{i=0}^k(g^{(i)})^{n_i}\), where \(g^{(0)}=g\).
Omit factors with exponent zero. No derivative of a solution
through order \(k\) vanishes identically.

Put \(q=\sum_{j=0}^k n_j\) and
\(\kappa=\sum_{j=1}^k jn_j\).
Clearly, \(f\) has a pole of multiplicity \(m\) at \(a\)
if and only if \(H\) has a pole of multiplicity
\(qm+\kappa\) at \(a\).
Thus any two solutions of \eqref{eq:main} share
\(\infty\) CM.

Let \(a\) be a pole of \(H\), if any.
Write
\[
 f(z)=c_f(z-a)^{-m_a}(1+O(z-a)),
\]
where \(m_a\) is the multiplicity of the pole of \(f\) at \(a\).
Comparison of leading coefficients gives
\[
 \lim_{z\to a}(z-a)^{qm_a+\kappa}H(z)
  =c_f^q\prod_{j=1}^k
     \left(\prod_{i=0}^{j-1}(-m_a-i)\right)^{n_j}.
\]
Thus \(c_f\) has at most \(q\) possible values.
For another solution \(g\), put \(C=c_g/c_f\). If \(g\not\equiv Cf\),
write \(g/(Cf)=1+c(z-a)^l+O((z-a)^{l+1})\), with \(c\ne0\).
Differentiate the first term of \(g/C-f\) and divide by \(f^{(j)}\).
The coefficient of \((z-a)^l\) in \(g^{(j)}/(Cf^{(j)})\) is
\(c\prod_{i=0}^{j-1}(l-m_a-i)/(-m_a-i)\).
This formula also holds when differentiation kills the first term.
Since \(C^q=1\), comparison in \(M[g]/M[f]=1\) gives
\[
          \sum_{j=0}^k n_j\prod_{i=0}^{j-1}
                      \frac{l-m_a-i}{-m_a-i}=0 .
\]
For \(l\le m_a\) all terms are nonnegative and the first is \(n_0>0\).
Thus \(l\ge m_a+1\). For every pair of solutions we have
\begin{equation}\label{eq:pole}
 g/C-f=O(z-a),\qquad \frac{g'}g-\frac{f'}f=O((z-a)^{m_a}).
\end{equation}
Here \(C\) may depend on \(a\). If \(g\equiv Cf\), both differences
vanish identically.

For any solution \(f\), put
\[
 A(f):=\frac{H}{f^q}
      =\prod_{j=1}^k\left(\frac{f^{(j)}}{f}\right)^{n_j}.
\]

A multiple \(Cf\) solves \eqref{eq:main} exactly when \(C^q=1\).
Thus for each \(f\) choose a solution \(g\) with
\(\nexists\,C\in\CC\) such that \(f\equiv Cg\).
Put \(u=g/f\) and \(T_*=T(R,f'/f)+T(R,g'/g)\).
The quotient rule gives
\[
 \frac{f^{(j+1)}}{f}
 =\left(\frac{f^{(j)}}{f}\right)'
  +\frac{f'}{f}\frac{f^{(j)}}{f}.
\]
Apply Lemma~\ref{lem:deriv} successively to this identity for \(f\)
and for \(g\). For \(1\le j\le k\) we get
\[
 T\left(R,\frac{f^{(j)}}{f}\right)
 +T\left(R,\frac{g^{(j)}}{g}\right)=O(T_*+1).
\]
Since \(u^q=A(f)/A(g)\), the first main theorem applied to
\(A(g)\) with \(a=0\) gives \(T(R,u)=O(T_*+1)\).
As \(u\) is nonconstant, \(T_*\) tends to infinity.

Differentiate \(g=uf\) \(j\) times and divide by \(uf\). Then
\begin{equation}\label{eq:comparison}
 \frac{g^{(j)}}{g}=\frac{f^{(j)}}{f}
 +\sum_{h=1}^jC^h_j\frac{u^{(h)}}{u}\frac{f^{(j-h)}}{f}.
\end{equation}
To expand the first term in powers of \(f'/f\), use
\[
 \frac{f^{(j)}}{f}
 =\prod_{i=0}^{j-1}\frac{f^{(i+1)}}{f^{(i)}}
 =\prod_{i=0}^{j-1}\left(\frac{f'}{f}
     +\frac{(f^{(i)}/f)'}{f^{(i)}/f}\right).
\]
By Lemma~\ref{lem:log}, the logarithmic derivative of \(f^{(i)}/f\)
has proximity \(o(T_*)\). The same holds for \(u^{(h)}/u\).
Thus \(f^{(j)}/f\) is monic of degree \(j\) in \(f'/f\).
By \eqref{eq:comparison}, \(g^{(j)}/g\) has the same leading term.

In \(A(g)-A(f)\) the terms of degree \(\kappa\)
cancel. Each remaining term contains a factor \(u^{(h)}/u\).
Use
\[
 A(f)=\frac{u^q}{1-u^q}(A(g)-A(f)),\qquad
 \frac{u^q}{1-u^q}\frac{u^{(h)}}u
 =-\frac1q\sum_{\omega^q=1}\frac{u^{(h)}}{u-\omega}.
\]
The last identity follows by factoring \(u^q-1\).
Apply Lemma~\ref{lem:log} to \(u-\omega\). All coefficients of the
monic equation for \(f'/f\) have proximity \(o(T_*)\).
Lemma~\ref{lem:root} now gives \(m(R,f'/f)=o(T_*)\).
The same holds for \(g'/g=f'/f+u'/u\) and, by the product above,
for \(f^{(j)}/f\).
Compare \cite[p.~79]{Steinmetz} and \cite[pp.~4--6]{ZYYL}.

Let \(Z(R)=\overline N(R,1/H)\) and \(v=u'/u=g'/g-f'/f\).
Since \(u\) is nonconstant, \(v\not\equiv0\).
The poles of \(f\) and \(g\) cancel in \(u=g/f\).
Thus \(v\) has only simple poles, all at zeros of \(H\).
Lemma~\ref{lem:log} gives \(m(R,v)=o(T_*)\). At each pole of \(f\) of order
\(m_a\), \eqref{eq:pole} gives a zero of \(v\) of order at least \(m_a\).
The first main theorem gives
\[
 N(R,f)\le N(R,1/v)\le T(R,v)+O(1)\le Z(R)+o(T_*).
\]
The logarithmic derivatives of \(f,g\) have only simple poles at
zeros and poles of \(H\). Thus
\[
     T_*\le 2Z(R)+2N(R,f)+o(T_*)\le4Z(R)+o(T_*).
\]

This estimate holds for any two solutions with nonconstant quotient.
The calculation uses \eqref{eq:pole} only at poles, so it also applies
when the solutions are entire. In particular, if \(H\) has no zeros,
then \(Z(R)=0\). This contradicts \(T_*\to\infty\). Hence any two
solutions for the same zero-free \(H\) are constant multiples of
each other.

Under our assumption of infinitely many solutions, for each \(f\)
we can choose \(g\) with \(g/f\) nonconstant. Since the poles of
\(f^{(j)}/f\) have order at most \(j\) and lie among the zeros and
poles of \(H\), we obtain
\begin{equation}\label{eq:prox}
 m\left(R,\frac{f^{(j)}}{f}\right)=o(\overline N(R,1/H)),\qquad
 T\left(R,\frac{f^{(j)}}{f}\right)=O(\overline N(R,1/H)).
\end{equation}
Suppose \(H\) has only finitely many zeros. At a zero of \(f\)
of multiplicity \(m_0\), all the other factors in \eqref{eq:main}
are holomorphic. Thus \(H\) has a zero of multiplicity at least
\(n_0m_0\). There are only finitely many choices for the zeros of
\(f\) and their multiplicities. Choose two solutions \(f,g\) with
the same zeros and multiplicities and with \(u=g/f\) nonconstant.
Then \(T(R,u)=O(\log R)\) along an unbounded sequence.
Lemma~\ref{lem:rational} shows that \(u\) is rational.
Since the poles of \(f\) and \(g\) also agree with multiplicity,
\(u\) has no zeros or poles in \(\CC\). This is impossible.
Thus \(H\) has infinitely many zeros. Counting an arbitrarily large
finite subset shows that \(\overline N(R,1/H)/\log R\) tends to infinity.

Put \(r=k-1\). Form a matrix with one row for each solution \(f\).
The columns are the distinct monomials in the variables listed below.
We work over the field of meromorphic functions on \(\CC\).
For \(j=1\) take only \(f'/f\). For \(2\le j\le k\) take
\[
             A(f),\quad \frac{f'}f,\quad\ldots,\quad
                         \frac{f^{(j-1)}}f .
\]
Choose the largest \(j\) for which the columns are independent.
Such a \(j\) exists. In fact, each value of \(f'/f\) in the field
determines \(f\) up to a constant factor, with at most \(q\) choices.
Thus \(f'/f\) takes infinitely many distinct values in the field.
No nonzero polynomial over this field can vanish at all of them.

Let \(b\not\equiv0\) be a polynomial over \(\CC\) in \(z\), the quotients
\(f^{(i)}/f\) of finitely many solutions and the derivatives of these
quotients, where \(1\le i\le k\). Its poles have bounded orders and
lie among the zeros and poles of \(H\).
By \eqref{eq:prox} and Lemma~\ref{lem:log}, for \(h\ge1\),
\[
 m\left(R,\left(\frac{f^{(i)}}{f}\right)^{(h)}\right)
 \le m\left(R,\frac{f^{(i)}}{f}\right)
 +m\left(R,\frac{(f^{(i)}/f)^{(h)}}{f^{(i)}/f}\right)
 =o(\overline N(R,1/H)).
\]
Since \(m(R,z)=O(\log R)\), every such \(b\) satisfies
\[
                   m(R,b)=o(\overline N(R,1/H)).
\]

Suppose a nonzero polynomial \(B\) of this type is holomorphic
at every pole of \(H\). Then there are infinitely many zeros of
\(H\) at which \(B\) does not vanish. Indeed, if \(B\) vanished
at all but finitely many zeros of \(H\), it could have only
finitely many poles. Jensen's formula would give
\begin{equation}\label{eq:jensen}
 \overline N(R,1/H)-O(\log R)\le N(R,1/B)-N(R,B)
                            \le m(R,B)+O(1),
\end{equation}
This contradicts \(m(R,B)+O(\log R)=o(\overline N(R,1/H))\).

Fix \(b\) and choose a positive integer \(C_1\) bounding its pole
orders. For a positive integer \(d\), let \(U\) run through all
monomials of total degree at most \(d\) in the \(j-1\) variables
other than \(f'/f\). For \(j=1\) take \(U=1\). Use the columns
\[
 U(f)\left(\frac{f'}f\right)^p,\qquad
 0\le p\le p_*=(4\kappa+1)d .
\]
There are \(h=(p_*+1)C^{j-1}_{d+j-1}\) columns. In particular,
\(h\) grows as \(d^j\). Denote these monomials by
\(N_1,\ldots,N_h\), with \(N_1=1\).
The columns are independent. Thus we can choose \(h\) solutions
\(f_1,\ldots,f_h\) for which the corresponding determinant is
not identically zero. Multiply row \(s\) by \(A(f_s)^d\).
The resulting determinant is
\[
 \Delta(z)=
 \left(\prod_{s=1}^h A(f_s)^d\right)
 \begin{vmatrix}
  1 & N_2(f_1) & \cdots & N_h(f_1)\\
  1 & N_2(f_2) & \cdots & N_h(f_2)\\
  \vdots & \vdots & \ddots & \vdots\\
  1 & N_2(f_h) & \cdots & N_h(f_h)
 \end{vmatrix}.
\]
Since \(A(f_s)=H/f_s^q\not\equiv0\) for each \(s\), we still have
\(\Delta\not\equiv0\). In the row for \(f\), the entries after
multiplication have the form
\begin{equation}\label{eq:entry}
 A(f)^d U(f)\left(\frac{f'}f\right)^p,\qquad
                     0\le p\le p_* .
\end{equation}
For each fixed \(U\), replace \(f_s'/f_s\) in the last factor by
\[
                \frac{f_s'}{f_s}-\frac{f_1'}{f_1}.
\]
By the binomial formula, this adds to each column a linear
combination of columns with lower powers for the same \(U\).
The determinant is unchanged.

At a pole of \(H\), the difference vanishes to order at least one
by \eqref{eq:pole}. The pole orders of \(A(f_s)\) and
\(f_s^{(i)}/f_s\) are \(\kappa\) and \(i\), respectively.
Since \(i\le k\le\kappa\), the pole order of \(A(f_s)^d U(f_s)\)
is at most \(2\kappa d\). Each product in the determinant uses
each column once. The exponents \(p\) in that product sum to
\(hp_*/2\). Thus \(\Delta\) has a zero of multiplicity at least
\[
            hp_*/2-2\kappa dh=dh/2
\]
at each pole of \(H\). At a zero of \(H\) use the original entries
in \eqref{eq:entry}. Their pole orders are at most
\(2\kappa d+p_*=C_3d\), where \(C_3=6\kappa+1\).
Thus every pole of \(\Delta\) has order at most \(C_3dh\).

Apply the conclusion proved using \eqref{eq:jensen} to
\(B=\Delta^{2C_1}b^{dh}\).
Indeed, at every pole of \(H\) the first factor has a zero of
multiplicity at least \(C_1dh\). The second factor has pole order
at most \(C_1dh\). Thus \(B\) is holomorphic there. Choose a zero
\(a\) of \(H\) at which \(B\) is nonzero or has a pole.
There are infinitely many such points.

Suppose first that \(\Delta\) has a zero of multiplicity \(m_1\) at \(a\).
Then \(\Delta^{2C_1}\) has a zero of multiplicity \(2C_1\cdot m_1\).
The product cannot vanish at \(a\). Thus \(b^{dh}\) must have a pole
of order at least \(2C_1\cdot m_1\). Its pole order is at most \(dh\cdot C_1\)
since each pole of \(b\) has order at most \(C_1\). Hence
\[
 2C_1\cdot m_1\le dh\cdot C_1 .
\]
Dividing both sides by \(2C_1\) gives \(m_1\le dh/2\).

Now suppose that \(b\) has a zero of multiplicity \(m_2\) at \(a\).
Then \(b^{dh}\) has a zero of multiplicity \(dh\cdot m_2\).
Thus \(\Delta^{2C_1}\) must have a pole of order at least \(dh\cdot m_2\).
Every pole of \(\Delta\) has order at most \(C_3dh\). Hence
\[
 dh\cdot m_2\le 2C_1C_3dh .
\]
Dividing by \(dh\) gives \(m_2\le 2C_1C_3\).
This bound is independent of \(d\) and \(h\).
We shall use it later when \(b\) is a Wronskian.

In each entry of the determinant keep the Laurent coefficients
of \((z-a)^l\) for \(-C_3d\le l\le d-1\).
Place these coefficients side by side in each row.
Let \(\theta\) be the rank of the resulting matrix over \(\CC\).
By invertible row operations over \(\CC\) we can make \(h-\theta\)
of its rows zero. Apply the same operations to the original matrix.
Every entry in those \(h-\theta\) rows is now \(O((z-a)^d)\).
In the other \(\theta\) rows each entry is \(O((z-a)^{-C_3d})\).
Each term in the determinant contains one entry from each row.
The row operations change the determinant only by a nonzero
constant factor. Hence
\[
 \Delta(z)
 =O\!\left(\bigl((z-a)^d\bigr)^{h-\theta}
           \bigl((z-a)^{-C_3d}\bigr)^\theta\right)
 =O\!\left((z-a)^{d(h-\theta)-C_3d\theta}\right).
\]
If the exponent exceeded \(dh/2\), then \(\Delta(a)=0\) and
\(m_1>dh/2\). This contradicts the bound for \(m_1\).
Divide \(d(h-\theta)-C_3d\theta\le dh/2\) by \(d\) and collect the terms in \(\theta\).
This gives \(h/2\le (C_3+1)\theta\). Multiplying by 2, we obtain
\begin{equation}\label{eq:rankbound}
 h\le 2(C_3+1)\theta .
\end{equation}

If \(f(a)\ne0\), each \(f^{(i)}/f\) is holomorphic at \(a\).
Since \(H(a)=0\), the factor \(A(f)^d=H^d/f^{qd}\) has a zero
of multiplicity at least \(d\). Thus all the retained coefficients
in this row are zero.

Suppose \(f\) has a zero of multiplicity \(m_0\) at \(a\). Write
\[
 f(z)=\sum_{l\ge m_0}c_l(z-a)^l,\qquad c_{m_0}\ne0.
\]
For \(0\le i\le k\), let \(h_i\) be the first index \(l\ge i\)
with \(c_l\ne0\). In particular, \(h_0=m_0\).
List the indices \(l<k\) with \(c_l\ne0\) and append \(h_k\).
Each \(h_i\) is the first index in this list that is at least \(i\).
Differentiation gives
\[
 f^{(i)}(z)=(z-a)^{h_i-i}
 \left(i!C^i_{h_i}c_{h_i}+O(z-a)\right).
\]
The coefficient in parentheses at \(a\) is nonzero. Thus the
multiplicity of the zero of \(H\) at \(a\) is
\[
 \sum_{i=0}^k n_i(h_i-i).
\]
There are at most \(2^r\) choices of indices below \(k\).
For each choice, every \(h_i\) is either fixed or equal to \(h_k\).
The term \(n_k(h_k-k)\) shows that the coefficient of \(h_k\)
in the sum is at least \(n_k>0\). Hence the multiplicity of the
zero of \(H\) determines \(h_k\) for each choice.

Use \(c_v/c_u\) for consecutive listed indices \(u<v\) as parameters.
Divide \(f^{(i)}\) by its first term. At order \(l\ge1\) the coefficient is
\begin{equation}\label{eq:taylor}
 \frac{C^i_{h_i+l}}{C^i_{h_i}}\frac{c_{h_i+l}}{c_{h_i}} .
\end{equation}
Its degree in the parameters is at most \(l\). Indeed, up to index
\(h_k\) the ratio is zero or a product of at most \(l\) parameters.
If \(h_i<h_k<h_i+l\), split it at \(h_k\). The two degrees are at
most \(h_k-h_i\) and \(h_i+l-h_k\) by induction.
Only \(c_{h_k+l}/c_{h_k}\) remains. The normalized series with powers
\(n_i\) multiply to \(H\) divided by its first term.
At order \(l\) the unknown has coefficient
\(\sum_{h_i=h_k} n_iC^i_{h_k+l}/C^i_{h_k}\ge n_k>0\).
All other products have degree at most \(l\) since their orders
sum to \(l\). This proves the bound.
\par For the quotient \(f^{(i)}/f\) we have
\[
 (z-a)^i\frac{f^{(i)}}{f}
 =
 \frac{\displaystyle\sum_{l\ge0}i!C^i_{m_0+l}
       \frac{c_{m_0+l}}{c_{m_0}}(z-a)^l}
      {\displaystyle\sum_{l\ge0}
       \frac{c_{m_0+l}}{c_{m_0}}(z-a)^l}.
\]
The denominator starts with 1. Thus division preserves the degree
bound. The shift in \eqref{eq:entry}
is at most \(C_3d\). Thus the retained coefficients have degree below
\((C_3+1)d\). For fixed \(a\) and list the same polynomials apply to
all rows. With \(s\) parameters only \(O(d^s)\) monomials occur,
uniformly in \(a,h_k\). Each multiplies a fixed row.
There are at most \(r\) parameters. Taking \(b=1\) in
\eqref{eq:rankbound} gives \(h=O(d^r)\). Since \(h\) grows as \(d^j\),
we have \(j\le r\). This excludes \(k=1\).

Suppose \(j=r\). By maximality the columns for \(j+1\) are
dependent. The new variable is \(A(f)\) when \(j=1\), and
\(f^{(r)}/f\) when \(j\ge2\).
Choose a minimal set of dependent columns. Relabel their monomials
as \(N_1(f),\ldots,N_s(f)\). These columns have rank \(s-1\).
Choose \(s-1\) solutions \(g_1,\ldots,g_{s-1}\) giving independent
rows. Append the row of an arbitrary solution \(f\). Then
\[
 \begin{vmatrix}
  N_1(g_1) & N_2(g_1) & \cdots & N_s(g_1)\\
  \vdots & \vdots & \ddots & \vdots\\
  N_1(g_{s-1}) & N_2(g_{s-1}) & \cdots & N_s(g_{s-1})\\
  N_1(f) & N_2(f) & \cdots & N_s(f)
 \end{vmatrix}=0 .
\]
Delete row \(s\) and column \(i\). Write \(M_i(z)\) for the
resulting minor \(M_{s,i}(z)\), since the row is fixed.
The corresponding cofactor is \((-1)^{s+i}M_i(z)\).
Expansion along the last row gives
\[
 \sum_{i=1}^s(-1)^{s+i}M_i(z)N_i(f)=0 .
\]
The minors depend only on the fixed rows. Each is a polynomial
in the quotients \(g_l^{(i)}/g_l\) with constant coefficients.
Since the fixed rows are independent, at least one minor is not
identically zero.
If any \(M_i\) vanished identically, the sum would give a dependence
among fewer columns. This contradicts minimality.

Divide by the smallest power of \(A(f)\) among the \(N_i(f)\).
At least one term now contains no factor \(A(f)\). Its coefficient
is not identically zero. The monomials are still distinct. Thus
\[
 J\left(z,A(f),\frac{f'}{f},\ldots,\frac{f^{(r)}}{f}\right)=0,
 \qquad J(z,0,\cdot)\not\equiv0 .
\]
Here \(J(z,0,\cdot)\) is a polynomial in the last \(r\) variables.
Let \(d_0\) be its total degree. For a nonzero polynomial \(U\), put
\[
 F(U)=U^{d_0} J\left(z,0,\frac{U'}{U},\ldots,\frac{U^{(r)}}{U}\right).
\]
Choose a point where the coefficients of \(J(z,0,\cdot)\) are finite
and do not all vanish. Prescribe \(U=1\) there and choose its first
\(r\) derivatives so that \(U^{(r)}F(U)\ne0\).
This gives a polynomial \(U\) of degree \(r\).
Since \(F(U-w)\) is polynomial in \(w\in\CC\), its values span
a finite dimensional space over \(\CC\). Choose a basis
\(\phi_1,\ldots,\phi_t\). Its Wronskian is
\[
 b(z)=
 \begin{vmatrix}
 \phi_1 & \phi_2 & \cdots & \phi_t\\
 \phi_1' & \phi_2' & \cdots & \phi_t'\\
 \vdots & \vdots & \ddots & \vdots\\
 \phi_1^{(t-1)} & \phi_2^{(t-1)} & \cdots & \phi_t^{(t-1)}
 \end{vmatrix}.
\]
Since the \(\phi_j\) are linearly independent over \(\CC\),
the Wronskian criterion gives \(b\not\equiv0\).

The basis functions and their derivatives are polynomials in
\(z\), the same quotients and their derivatives. Hence so is \(b\).
It may have poles at both the zeros and the poles of \(H\).
Choose a positive integer \(C_2\) bounding the pole orders of \(b\),
the entries and minors of the Wronskian matrix, and the coefficients of~\(J\).

Apply the argument leading to \eqref{eq:rankbound} with \(C_1=C_2\).
At each point \(a\) obtained in this way, any zero of \(b\)
has multiplicity \(m_2\le 2C_2C_3\).

Put \(g=U-U(a)\). We may choose \(a\) so that
\[
 F(g)\not\equiv0,\qquad g^{(i)}(a)\ne0\quad(1\le i\le r).
\]
Indeed, only finitely many constants \(w\) give \(F(U-w)\equiv0\)
since \(F(U)\not\equiv0\). Each equation \(U(a)=w\) has only finitely
many roots. Each derivative \(U^{(i)}\), \(1\le i\le r\), also has
only finitely many zeros.

Write \(F(g)=\sum_{i=1}^t v_i\phi_i\) with constant
coefficients. Since \(F(g)\not\equiv0\), we may number the basis
so that \(v_1\ne0\). Let \(b\) denote the Wronskian in this
order. Only its sign can change, so the bounds at \(a\) still hold.
Replace the first column by \(F(g)\) and its derivatives.
By linearity in this column,
\[
 \begin{vmatrix}
 F(g) & \phi_2 & \cdots & \phi_t\\
 (F(g))' & \phi_2' & \cdots & \phi_t'\\
 \vdots & \vdots & \ddots & \vdots\\
 (F(g))^{(t-1)} & \phi_2^{(t-1)} & \cdots & \phi_t^{(t-1)}
 \end{vmatrix}
 =v_1 b(z).
\]
Indeed, each term with \(i\ge2\) has two equal columns and vanishes.

Delete row \(i+1\) and column~1. The minor \(M_{i+1,1}(z)\) is
unchanged since we replaced only the first column.
The cofactor is \((-1)^i M_{i+1,1}(z)\), since
\((-1)^{(i+1)+1}=(-1)^i\).
Expansion along the first column gives
\[
 v_1 b(z)=\sum_{i=0}^{t-1}(-1)^i M_{i+1,1}(z)(F(g))^{(i)}(z).
\]
For \(t=1\) the empty minor is \(M_{1,1}=1\), so \(F(g)=v_1\phi_1\).

Let \(\nu\) be the lowest exponent in the Laurent series of \(F(g)\)
at \(a\). Since the poles of each \(\phi_i\) have order at most \(C_2\),
we have \(\nu\ge-C_2\). Each differentiation lowers the lowest
exponent by at most one. The poles of the minors also have order
at most \(C_2\). Thus for \(0\le i\le t-1\),
\[
 M_{i+1,1}(z)(F(g))^{(i)}(z)=O\!\left((z-a)^{\nu-i-C_2}\right).
\]
The smallest exponent here occurs at \(i=t-1\).
Since \(v_1\ne0\), we obtain
\[
 b(z)=O\!\left((z-a)^{\nu-(t-1)-C_2}\right).
\]
If the exponent exceeded \(2C_2C_3\), then \(b(a)=0\) and
\(m_2>2C_2C_3\). This contradicts the bound for \(m_2\).
Consequently
\[
 \nu-(t-1)-C_2\le2C_2C_3,\qquad
 -C_2\le\nu\le2C_2C_3+C_2+t-1 .
\]

Only the list \(1,\ldots,r,h_k\) has \(r\) parameters.
For these rows substitute
\(A(f)=\prod_{i=1}^k(f^{(i)}/f)^{n_i}\) in \(J\).
The coefficient of \((z-a)^{\nu-d_0}\) vanishes. It is polynomial
in the ratios, of bounded degree since \(\nu\) and the pole orders
are bounded. Only now set \(c_{h_k}/c_r=0\) in this polynomial.
For \(l\ge0\),
\(c_{h_k+l}/c_1=(c_{h_k+l}/c_{h_k})(c_{h_k}/c_r)(c_r/c_1)\).
Thus the tail vanishes. Take the earlier ratios from \(g\).
Then \(f/c_1\) becomes \(g/g'(a)\) formally. Since \(\deg g=r<k\),
the factor \(f^{(k)}/f\) becomes \(g^{(k)}/g=0\). Thus the product
for \(A(f)\) vanishes and \(J\) becomes
\[
 J\left(z,0,\frac{g'}{g},\ldots,\frac{g^{(r)}}{g}\right)
 =\frac{F(g)}{g^{d_0}}.
\]
Since \(g(a)=0\) and \(g'(a)\ne0\), the first term of \(g^{d_0}\)
is \(g'(a)^{d_0}(z-a)^{d_0}\). Thus the Laurent series of \(F(g)/g^{d_0}\)
starts with a nonzero multiple of \((z-a)^{\nu-d_0}\).
This proves that the polynomial relation in the ratios is nonzero.

A nonzero constant relation gives no rows. Otherwise choose the
last axis where the leading homogeneous part is nonzero.
After scaling, the relation is monic in the last variable of degree
equal to its total degree. Division bounds the last exponent without
raising total degree. Thus \(\theta=O(d^{r-1})\), contrary to
\eqref{eq:rankbound}, since \(h\) grows as \(d^r\).

Hence \(1\le j\le r-1=k-2\). This excludes \(k=2\) as well.
The columns for \(j+1\) give a nonzero polynomial relation in
\(A(f),f'/f,\ldots,f^{(j)}/f\). Substitute \(A(f)=H/f^q\)
and clear denominators. Indeed, each monomial has the form
\[
 A(f)^{p_0}\prod_{i=1}^j\left(\frac{f^{(i)}}{f}\right)^{p_i}
 =H^{p_0} f^{-qp_0-\sum_{i=1}^j p_i}
   \prod_{i=1}^j(f^{(i)})^{p_i}.
\]
The powers of the derivatives determine \(p_1,\ldots,p_j\).
The power of \(f\) then determines \(p_0\).
Thus all solutions satisfy a common relation
\begin{equation}\label{eq:phi}
              \Phi(z,f,\ldots,f^{(d_1)})=0,\qquad d_1\le k-2 ,
\end{equation}
where \(\Phi\) is a nonzero polynomial in its last \(d_1+1\)
variables with meromorphic coefficients.

We next prove that for arbitrarily large integers \(n\) there are
\(n\) distinct solutions, one of them denoted by \(f\), and a disk
\(z=z_n+s_nw,\ |w|\le 2n,\ s_n\ne0\), with the following properties.
All derivatives of order \(0\) through \(k\) of these solutions are
holomorphic and nonzero on the disk. Each selected solution \(g\)
satisfies
\begin{equation}\label{eq:disks}
 \begin{aligned}
  \left|\frac{g^{(i)}(z)}{f^{(i)}(z)}-1\right|&<\frac1n
                                      &&(0\le i\le k),\\
  \left|s_n\frac{f^{(i+1)}(z)}{f^{(i)}(z)}-1\right|&<\frac1n
                                      &&(0\le i<k).
 \end{aligned}
\end{equation}
We can use the same \(f\) for all \(n\).

\step{Case 1. \(H\) is entire.}
All the solutions are entire in this case.
Choose a sequence of solutions starting with \(f\), no two constant
multiples. All are transcendental since \(H\) has infinitely many zeros.
Fix a finite initial set of solutions. Let \(R\) tend to infinity
outside the union of their exceptional sets in \eqref{eq:wv-limit}.
Fix a member \(g\) and let \(|a|=R\).
The expression \(\alpha_g\log|1+w/\alpha_g|\) tends to \(\operatorname{Re} w\)
locally uniformly. Hence \eqref{eq:wv-limit} bounds
\(|g(a+aw/\alpha_g)|/M(R,g)\) by \(e^{\operatorname{Re} w}+o(1)\).
By Montel's theorem the scaled functions form a normal family.
For any limit \(h\), we have \(|e^{-w}h(w)|\le1\) on \(\CC\).
Liouville's theorem therefore gives \(h(w)=ce^w\), \(|c|\le1\).
By Weierstrass's theorem the derivatives of every order converge
locally uniformly along the same subsequence. Taking their product
in \eqref{eq:main} gives
\[
 \frac{H(a+aw/\alpha_g)}{M(R,g)^q}
 \left(\frac a{\alpha_g}\right)^\kappa=c^qe^{qw}+o(1).
\]

For \(|g(a)|=M(R,g)\) we have \(|c|=1\). Hence
\(M(R,H)\ge(1-o(1))M(R,g)^q(\alpha_g/R)^\kappa\).
Now choose \(|H(z_n)|=M(R,H)\). At \(a=z_n\) the bound gives
\(1\le |c|^q\le1\) for every limit. Evaluating the product and its
logarithmic derivative at zero gives
\[
 M(R,H)\sim M(R,g)^q(\alpha_g/R)^\kappa,\qquad
 \frac{z_nH'(z_n)}{\alpha_g H(z_n)}=q+o(1).
\]
Comparing \(g\) with \(f\) in the second formula gives
\(\alpha_g/\alpha_f=1+o(1)\). The first then gives
\(M(R,g)/M(R,f)=1+o(1)\).
Put \(s_n=z_n/\alpha_f,\ z=z_n+s_n w\).
On a common subsequence \(g(z)/f(z_n)\) converges locally
uniformly to \(\zeta_g e^w\), with \(\zeta_f=1\).
The products agree, so \(\zeta_g^q=1\). Replace \(g\) by \(g/\zeta_g\).
The new functions still solve \eqref{eq:main}, and they remain
distinct since we started with no two constant multiples.
The convergence holds also for the derivatives with respect to \(w\).
The limit \(e^w\) has no zeros. For the first \(n\) solutions,
choose \(R\) so large that the functions and their derivatives
through order \(k\) have no zeros on the scaled disk \(|w|\le2n\)
and that both inequalities in \eqref{eq:disks} hold there.

\step{Case 2. \(H\) has a pole.}
Let \(S\) consist of the zeros and poles of \(H\), and put
\(\Omega=\CC\setminus S\). We use the following observation twice.
A family of holomorphic zero-free functions \(G\) on a domain is
normal if the products \(M[G]\) are locally uniformly bounded.
Otherwise Lemma~\ref{lem:zalc} gives a nonconstant limit of
\(G_\nu(a_\nu+s_\nu w)\). Hurwitz's theorem, applied also to
the reciprocals, shows that the limit is entire and zero-free.
Derivatives converge on compact sets. The new product is
\(s_\nu^\kappa M[G_\nu](a_\nu+s_\nu w)\), which tends to zero.
Some derivative of the limit vanishes identically. A zero-free
polynomial is constant, a contradiction.

On \(\Omega\) all solutions are holomorphic and zero-free and their
products equal \(H\). Thus every sequence has a subsequence
converging locally uniformly in the spherical metric.
A limit identically zero is impossible by \eqref{eq:main} and
Cauchy's formula. A limit identically infinite is also impossible.
Indeed, fix a pole \(a\) of \(H\) and take a small circle enclosing
no other point of \(S\). Then \(1/g_\nu\) is holomorphic throughout
the disk and would tend to zero on the circle.
Its coefficient of \((z-a)^{m_a}\) would tend to zero by Cauchy's
formula. Yet it is the reciprocal of one of finitely many possible
nonzero leading coefficients. All other limits are holomorphic and
zero-free by Hurwitz's theorem. In particular the solutions are
locally uniformly bounded on \(\Omega\).

Thus there are distinct solutions \(g_\nu\) tending locally uniformly
on \(\Omega\) to a holomorphic zero-free function \(f\).
At a zero of \(H\) apply the maximum principle to differences on a
small disk. At a pole \(a\) first multiply by \((z-a)^{m_a}\).
This gives convergence across the center in both cases. The leading
coefficient at \(a\) is preserved in the limit. Hence \(f\) is a
meromorphic solution in the plane. Discard \(f\) itself from the sequence.

Write \(d(z)=\operatorname{dist}(z,S)\).
Suppose first that \(d(z)|f'(z)/f(z)|\) is unbounded on \(\Omega\).
Take \(z_\nu\) where this expression tends to infinity.
On the disk of radius \(d(z_\nu)/2\) about \(z_\nu\), maximize
\(|f'/f|\) times the distance to the boundary. At a maximizing
point \(a_\nu\) set \(s_\nu=f(a_\nu)/f'(a_\nu)\).
The boundary distance divided by \(|s_\nu|\) tends to infinity.
For bounded \(w\) the distance at \(a_\nu+s_\nu w\) is at least
half the distance at \(a_\nu\) for large \(\nu\). By maximality,
\[
 \left|s_\nu\frac{f'}f(a_\nu+s_\nu w)\right|\le 2 .
\]
The value inside the absolute signs is 1 at zero. By Montel's
and Liouville's theorems a subsequence converges locally uniformly
to 1 in the plane. Integration gives
\[
                  f(a_\nu+s_\nu w)/f(a_\nu)\longrightarrow e^w .
\]
By Cauchy's formula, for each \(n\) we can first choose a disk
\(|w|\le2n\) in this sequence on which the second inequality in
\eqref{eq:disks} holds. All derivatives through order \(k\)
are nonzero there. Keep this disk fixed. Local convergence to \(f\)
now gives \(n-1\) other solutions satisfying the first inequality
there, also with nonzero derivatives. This gives \eqref{eq:disks}.

It remains to rule out the other possibility. Assume that
\begin{equation}\label{eq:dist}
                    d(z)\left|\frac{f'(z)}{f(z)}\right|\le C_4
                        \qquad(z\in\Omega).
\end{equation}

We show that for any solution \(g\),
\begin{equation}\label{eq:larger}
       d(z)\left|\frac{g'(z)}{g(z)}\right|\le C_5
                \quad\text{if }z\in\Omega,\quad |g(z)|\ge |f(z)|.
\end{equation}
Set \(\rho=d(z)/4\) and put
\[
       F(w)=\frac{f(z+\rho w)}{f(z)},\qquad
       G(w)=\frac{g(z+\rho w)}{g(z)} .
\]
For \(|w|\le2\), the segment from \(z\) to \(z+\rho w\) stays at
distance at least \(d(z)/2\) from \(S\). Integration of \eqref{eq:dist}
gives \(|F(w)|\le e^{C_4}\). By Cauchy's estimates \(M[F]\) is
uniformly bounded on \(|w|<1\). The same holds for \(M[G]\), since
\[
 M[G](w)=\frac{\rho^\kappa H(z+\rho w)}{g(z)^q}
        =\left(\frac{f(z)}{g(z)}\right)^q M[F](w).
\]
The observation above shows that the functions \(G\) form a normal
family on the unit disk. If \(|G'(0)|\) were unbounded, we could
take a spherically convergent subsequence with \(|G'(0)|\to\infty\).
Since \(G(0)=1\), its limit is finite near zero. Convergence is
then Euclidean on a smaller closed disk. Cauchy's formula gives
a contradiction. This proves \eqref{eq:larger}.

Along any ray avoiding \(S\) for \(1\le s\le R\), consider
\[
      \max\bigl\{0,\log|f(se^{\ii\theta})|,\log|g(se^{\ii\theta})|\bigr\}.
\]
It is absolutely continuous in \(s\). Where the maximum is attained
by the last term, \eqref{eq:larger} applies. Elsewhere use
\eqref{eq:dist} or the constant zero. The absolute value of the
derivative is at most \(2\pi C_6/d(se^{\ii\theta})\) almost everywhere.
Let \(\dd A\) denote plane area. Integrate and take the angular mean.
Only countably many rays need be omitted, so
\begin{equation}\label{eq:ray}
 m(R,g)\le m(1,f)+m(1,g)+
          C_6\int_{1<|z|<R}\frac{\dd A(z)}{|z|d(z)} .
\end{equation}

Put \(R=e^x\), \(x\ge0\). We estimate the integral just obtained
and another one needed below. Write
\[
 \begin{aligned}
 J(x)&=\int_{1<|z|<e^x}\frac{\dd A(z)}{|z|d(z)},\\
 I(x)&=\sum_{j<k}\int_{1<|z|<e^x}
      \left|\frac{f^{(j+1)}}{f^{(j)}}\right|\frac{\dd A(z)}{|z|},\\
 Y(x)&=1+T(e^x,H)+\sum_{j<k}T(e^x,f^{(j)}).
 \end{aligned}
\]
The function \(Y\) is continuous and nondecreasing.
Since \(H\) has infinitely many zeros, \(Y(x)/x\to\infty\).
For \(y\in\RR\) write
\[
 A(y)=\sum_{j<k}\bigl(m(e^y,f^{(j)})+m(e^y,1/f^{(j)})\bigr).
\]
Consider the two choices
\[
       (K(x),D(y))=(J(x),1)\quad\text{or}\quad (I(x),A(y)).
\]
We prove the same estimate for both. For \(0\le x<L\) and
\(0<\rho\le(L-x)/2\), we claim that
\begin{equation}\label{eq:area}
 K(x)\le C_7\left(x+\frac1\rho\int_{-L}^L D(y)\,\dd y
                       +\frac{\rho Y(L)}{L-x}\right).
\end{equation}

Set \(z=e^w,\ w=y+\ii\theta\). In the rectangle
\(0<y<x,\ 0\le\theta<2\pi\), the integrand of \(J\) with respect
to \(\dd A(w)\) is \(|e^w|/d(e^w)\). It satisfies
\[
 \frac{|e^w|}{d(e^w)}\le 2+\frac2\rho+
    2\sum_{\substack{e^\zeta\in S\\|\zeta-w|<\rho}}\frac1{|w-\zeta|}.
\]
Indeed, if \(d(z)<|z|/2\), choose a nearest \(a\in S\).
Then \(\zeta=w+\log(1+(a-z)/z)\) satisfies
\(|w-\zeta|\le2d(z)/|z|\). Use the sum if \(|w-\zeta|<\rho\)
and \(2/\rho\) otherwise. When \(d(z)\ge|z|/2\), the first term suffices.

For \(F=f^{(j)}\) the integrand of \(I\) is
\(|\nabla u(w)|=|e^wF'(e^w)/F(e^w)|\), where \(u(w)=\log|F(e^w)|\).
Use the Poisson--Jensen formula on \(B(w,\rho)\)
\cite[pp.~25--26, Theorem~2.2.1]{Laine}. For almost every center
\(w\) neither the center nor the boundary meets a zero or pole.
At the center the Poisson kernel has gradient of modulus \(2/\rho\).
A zero or pole at \(\zeta\) contributes, per unit multiplicity, at most
\[
 \left|-\frac1{\zeta-w}+\frac{\overline{\zeta-w}}{\rho^2}\right|
 =\frac1{|\zeta-w|}-\frac{|\zeta-w|}{\rho^2}.
\]
Differentiation at the center therefore gives
\begin{equation}\label{eq:gradient}
 |\nabla u(w)|\le
 \frac1{\pi\rho}\int_0^{2\pi}|u(w+\rho e^{\ii\phi})|\,\dd\phi
 +\sum_{|\zeta-w|<\rho}\frac{|m_\zeta|}{|w-\zeta|},
\end{equation}
where \(m_\zeta\) is the signed order of \(F(e^\xi)\) at \(\zeta\).

Integrate both bounds over the rectangle. For fixed \(\phi\), the
translation by \(\rho e^{\ii\phi}\) leaves the height equal to one
period. The real parts stay in \([-L,L]\). The integral of \(|u|\)
over one period at \(y\) is \(2\pi(m(e^y,F)+m(e^y,1/F))\).
Thus the first term of \eqref{eq:gradient}, summed over \(j\), gives
at most \(4\pi\rho^{-1}\int_{-L}^L A(y)\,\dd y\).

For the sums, group the translates \(\zeta+2\pi l\ii\), \(l\in\ZZ\),
with \(0\le\operatorname{Im}\zeta<2\pi\). Translate \(w\) back
by \(2\pi l\ii\) in each integral. The rectangles have disjoint
interiors. By Tonelli's theorem the total per unit multiplicity is
at most \(\int_{|w|<\rho}|w|^{-1}\,\dd A(w)=2\pi\rho\).
Let \(n(t)\) count the zeros and poles of \(H,f,\ldots,f^{(k-1)}\)
in \(0<|z|\le e^t\), with multiplicities. We obtain
\[
 K(x)\le C_8\left(x+\frac1\rho\int_{-L}^L D(y)\,\dd y+
                                      \rho n(x+\rho)\right).
\]
Each point in this count contributes at least \(L-x-\rho\ge(L-x)/2\)
to the integrated count at \(e^L\). The first main theorem gives
\[
 \frac{L-x}{2}\,n(x+\rho)
 \le\sum_{F=H,f,\ldots,f^{(k-1)}}\bigl(N(e^L,F)+N(e^L,1/F)\bigr)
 \le C_9Y(L).
\]
This proves \eqref{eq:area}.

For the rest of the argument under \eqref{eq:dist}, we take limits
in density in the variable \(x=\log R\). Thus \(U=o(Y)\) means
that for each \(\varepsilon>0\),
\[
       |\{x\in[0,X]: |U(x)|>\varepsilon Y(x)\}|=o(X)
                         \quad(X\to\infty).
\]
Sets of finite logarithmic measure in \(R\ge1\) have finite
length in \(x\). We show that \(K=o(Y)\) whenever
\begin{equation}\label{eq:average}
         \int_0^X\frac{D(y)+D(-y)}{Y(y)}\,\dd y=o(X).
\end{equation}
Divide \([0,X]\) at the points where \(Y\) first reaches \(2^jY(0)\).
End the last interval at \(X\). On each interval \([a,L]\),
\(Y(L)\le2Y(a)\). For \(a\le x<L\), \eqref{eq:area} gives
\[
 \frac{K(x)}{Y(x)}\le C_{10}\left(
     \frac{x}{Y(x)}+\frac{1}{\rho Y(a)}\int_{-L}^L D(y)\,\dd y
     +\frac{\rho}{L-x}\right).
\]
Take \(C_{10}\ge1,\ 0<\varepsilon<1\) and
\(\rho=\varepsilon(L-x)/(4C_{10})\). For large \(x\) the first
and last terms together contribute at most \(\varepsilon/2\).
Thus \(K(x)>\varepsilon Y(x)\) requires
\[
          L-x\le\frac{8 C_{10}^2}{\varepsilon^2Y(a)}
                                 \int_{-L}^L D(y)\,\dd y .
\]
This bounds the exceptional length on \([a,L]\) for large \(x\).
For fixed \(y\in[0,X]\), sum \(1/Y(a)\) over intervals with
\(L\ge y\). The first term is at most \(2/Y(y)\). Each next term
is half the preceding one. Thus
\[
 \sum_{[a,L]}\frac1{Y(a)}\int_{-L}^L D(y)\,\dd y
 \le4\int_0^X\frac{D(y)+D(-y)}{Y(y)}\,\dd y=o(X).
\]
This proves the assertion.

For \(D=1\), \eqref{eq:average} follows from \(Y(y)\to\infty\).
Thus \(J=o(Y)\). By \eqref{eq:ray}, \(m(R,g)=o(Y(x))\) for
every fixed solution \(g\).
Every solution \(g\) has \(N(R,g)=N(R,f)\le Y(x)\).
Thus \(T(R,g)\le 2Y(x)\) outside a set of density zero.
Lemma~\ref{lem:log} now gives, for each fixed \(i\ge1\),
\[
 m(R,g^{(i)})\le m(R,g)+m(R,g^{(i)}/g)=o(Y(x)).
\]
A pole of order \(m_a\) has order \(m_a+i\le(i+1)m_a\)
after \(i\) differentiations. Hence, for \(i\ge0\),
\begin{equation}\label{eq:small}
 m(R,g^{(i)})=o(Y(x)),\qquad
 T(R,g^{(i)})\le(i+1)N(R,f)+o(Y(x)).
\end{equation}
By \eqref{eq:main}, \(m(R,H)\le\sum_{i=0}^k n_i m(R,f^{(i)})=o(Y(x))\).
Also \(N(R,H)\le(q+\kappa)N(R,f)\). By the definition of \(Y\),
\begin{equation}\label{eq:count}
 Y(x)\le\bigl(q+\kappa+k(k+1)/2\bigr)N(R,f)+o(Y(x)).
\end{equation}

We shall need arbitrarily many linearly independent solutions.
Suppose instead that their span over \(\CC\) is finite dimensional.
Choose a basis consisting of solutions. Substitute a linear combination of this basis in
\eqref{eq:main} at every point of \(\Omega\). The resulting
polynomial equations in the coefficients have as their common zeros
exactly the coefficient vectors of solutions, by the identity theorem.
Choose as many points of \(\Omega\) as there are
basis functions so that the matrix of values is invertible.
Otherwise all value rows lie in a proper subspace, contrary to
linear independence. The bounds on the solution family at those
points bound all coefficients. The polynomial equations have
degree at most \(q\) in the coefficients. Their span is finite
dimensional, so a finite subset gives the same common zeros.
The set of coefficient vectors is therefore a compact analytic
subset of a complex Euclidean space. By the consequence of
Lemma~\ref{lem:remmert} it is finite. This is impossible.

For any \(s>k\) choose linearly independent solutions \(g_1,\ldots,g_s\).
By \cite[Proposition~1.4.2]{Laine},
\[
 W_s=
 \begin{vmatrix}
  g_1&g_2&\cdots&g_s\\
  g_1'&g_2'&\cdots&g_s'\\
  \vdots&\vdots&&\vdots\\
  g_1^{(s-1)}&g_2^{(s-1)}&\cdots&g_s^{(s-1)}
 \end{vmatrix}\not\equiv0 .
\]
For any meromorphic \(b,u_1,\ldots,u_s\),
\[
 W(bu_1,\ldots,bu_s)=b^sW(u_1,\ldots,u_s).
\]
Indeed, by Leibniz' rule the new matrix is obtained from the old
one by left multiplication by a lower triangular matrix with
all diagonal entries equal to \(b\). Take out \(g_1\) and expand
along the first column. We get
\[
 W_s=g_1^s W\bigl((g_2/g_1)',\ldots,(g_s/g_1)'\bigr).
\]
At a common pole \(a\), the quotient \(g_i/g_1\) is regular
and nonzero. By \eqref{eq:pole}, its derivative is divisible by
\((z-a)^{m_a}\). Apply the common factor formula again to these
\(s-1\) functions. The resulting lower bound is
\(-sm_a+(s-1)m_a=-m_a\) for the first exponent of \(W_s\).
Thus \(N(R,W_s)\le N(R,f)\). Jensen's formula gives
\begin{equation}\label{eq:W}
 \frac1{2\pi}\int_0^{2\pi}\log|W_s(Re^{\ii\theta})|\,\dd\theta
       \ge -N(R,f)-O_s(1).
\end{equation}

For \(l\ge k\), divide \((g_i^{(l)})^q\) by \eqref{eq:main}.
Away from the zeros and poles of the factors we have
\[
 q\log|g_i^{(l)}|
 \le\log|H|+\sum_{j:\,n_j>0}n_j
                    \log^+\left|\frac{g_i^{(l)}}{g_i^{(j)}}\right|.
\]
For \(l>j\) each ratio has proximity \(o(Y(x))\) by
Lemma~\ref{lem:log} and \eqref{eq:small}. For \(l=j\) it is 1.
Use \(|W_s|\le s!\prod_{l=0}^{s-1}\max_i|g_i^{(l)}|\).
In the first \(k\) rows use \eqref{eq:small}. In each remaining
row keep \(\log|H|\) and bound the maximum of the nonnegative
terms by their sum over \(i\). Taking circular means gives
\[
 \frac q{2\pi}\int_0^{2\pi}\log|W_s(Re^{\ii\theta})|\,\dd\theta
 \le (s-k)\bigl(m(R,H)-m(R,1/H)\bigr)+o(Y(x)).
\]
Since \(m(R,H)=o(Y(x))\), \eqref{eq:W} yields
\begin{equation}\label{eq:Hinv}
           \frac{s-k}{q}m(R,1/H)\le N(R,f)+o(Y(x)).
\end{equation}
Given \(\varepsilon>0\), first fix \(s>k+2q/\varepsilon\).
We use only the chosen \(s\) solutions for this \(\varepsilon\).
The right side is at most \(2Y(x)\) outside a set of density zero.
Hence \(m(R,1/H)=o(Y(x))\).

For every \(0\le j\le k\), even if \(n_j=0\), we have
\[
 \frac1{(f^{(j)})^{n_k}}=\frac1H
 \left(\frac{f^{(k)}}{f^{(j)}}\right)^{n_k}
 \prod_{i<k}(f^{(i)})^{n_i}.
\]
The quotient has small proximity as above. Taking proximities
and using \eqref{eq:small} gives
\begin{equation}\label{eq:both}
 m(R,f^{(j)})+m(R,1/f^{(j)})=o(Y(x))\qquad(0\le j\le k).
\end{equation}

By \eqref{eq:both}, \(A(x)/Y(x)\) tends to zero in density.
It is bounded on \(x\ge0\) by the first main theorem.
Also \(A(-x)=O(1+x)\) by the Laurent expansions at zero.
Since \(Y(x)/x\to\infty\), the function
\((A(x)+A(-x))/Y(x)\) is bounded and tends to zero in density.
Its mean on \([0,X]\) tends to zero. Indeed, for any fixed
\(\varepsilon>0\), the part above \(\varepsilon\) contributes
\(o(X)\) to the integral, and the rest contributes at most
\(\varepsilon X\). This proves \eqref{eq:average} for \(D=A\).
Consequently
\begin{equation}\label{eq:Ismall}
                              I(x)=o(Y(x)).
\end{equation}

We now use the distinct solutions \(g_\nu\) converging to \(f\)
to construct a nonzero entire function with many zeros.
Remove from \(\Omega\) the zeros of all \(f^{(j)}\) for \(j\le k\).
The remaining domain \(\Omega_1\) is connected. On it write
\[
 x_j=\frac{g_\nu^{(j)}}{f^{(j)}}\qquad(0\le j\le k).
\]
These quotients tend to 1 locally uniformly. Subtracting successive
partial products in \(\prod_j x_j^{n_j}=1\) gives
\begin{equation}\label{eq:var}
 \sum_{j=0}^k a_{\nu j}(x_j-1)=0,\qquad
 a_{\nu j}=\prod_{i<j}x_i^{n_i}\sum_{l=0}^{n_j-1}x_j^l
       \longrightarrow n_j .
\end{equation}
An empty sum is zero. Fix \(z_*\in\Omega_1\) and set
\(\epsilon_\nu=\max_{j<k}|x_j(z_*)-1|\).
For large \(\nu\) the coefficient \(a_{\nu k}\) is nonzero near
\(z_*\). Since \(x_j'=(f^{(j+1)}/f^{(j)})(x_{j+1}-x_j)\),
\eqref{eq:var} gives a linear homogeneous system for the first
\(k\) differences \(x_j-1\). Thus \(\epsilon_\nu>0\) by uniqueness,
since \(g_\nu\ne f\).

Divide the differences by \(\epsilon_\nu\). Pass to a subsequence
on which the initial vectors converge to a vector of maximum norm 1.
On every compact subset of \(\Omega_1\), \(a_{\nu k}\) is eventually
nonzero and the system coefficients converge uniformly.
Continuous dependence for linear systems gives local uniform convergence
near \(z_*\). A finite chain of overlapping disks gives convergence
along any path in \(\Omega_1\). The limits are single valued since
the quotients are. Write \(v_j=\lim (x_j-1)/\epsilon_\nu\).
For \(j=k\) this limit follows from \eqref{eq:var}. We obtain
\begin{equation}\label{eq:linear}
 v_j'=\frac{f^{(j+1)}}{f^{(j)}}(v_{j+1}-v_j)\quad(0\le j<k),\qquad
 v_k=-\frac1{n_k}\sum_{j<k}n_jv_j .
\end{equation}
If \(v_0\equiv0\), these identities give \(v_j\equiv0\) successively,
contrary to the initial norm.

At a fixed pole \(a\) of \(f\) the leading coefficients of \(g_\nu\)
eventually equal that of \(f\). They converge and have only finitely
many possible values. The starting index may depend on \(a\).
By \eqref{eq:pole}, \(g_\nu/f-1\) then vanishes
to order at least \(m_a+1\). At a zero of \(f\), Rouch\'e's theorem
gives the same number of zeros of \(g_\nu\) in a small disk for large
\(\nu\). All must be at its center since \(n_0>0\) and there is no
other zero of \(H\) in the disk. Thus \(g_\nu/f\) extends there.
At every other omitted point \(f\) is regular and nonzero,
so \(g_\nu/f\) is holomorphic there as well.

Consequently \((g_\nu/f-1)/\epsilon_\nu\) is eventually holomorphic
near each omitted point. Convergence on a small circle and Cauchy's
formula extend \(v_0\) to an entire function with the stated zeros.
By the first main theorem,
\begin{equation}\label{eq:lower}
 m(R,v_0)=T(R,v_0)\ge N(R,1/v_0)-O(1)\ge N(R,f)-O(1).
\end{equation}

By \eqref{eq:linear}, \(v_{j+1}=v_j+v_j'f^{(j)}/f^{(j+1)}\).
Thus all \(v_j\) extend meromorphically to the plane.
Put \(V=(v_0,\ldots,v_{k-1})\) with the maximum norm.
Then \(|v_{j+1}-v_j|\le C_{11}\|V\|\) for \(j<k\), where
\(C_{11}=\max(2,q/n_k)\) by the formula for \(v_k\).
Take \(se^{\ii\theta}\in\Omega_1\) for \(1\le s\le R\). This
excludes at most countably many directions. By \eqref{eq:linear},
\[
 \left\|\frac{\dd}{\dd s} V(se^{\ii\theta})\right\|
 \le C_{11}\|V(se^{\ii\theta})\|
 \sum_{j<k}\left|\frac{f^{(j+1)}}{f^{(j)}}(se^{\ii\theta})\right|.
\]
By Gronwall's inequality,
\[
 \log^+|v_0(Re^{\ii\theta})|
 \le\log^+\|V(e^{\ii\theta})\|
   +C_{11}\sum_{j<k}\int_1^R
       \left|\frac{f^{(j+1)}}{f^{(j)}}(se^{\ii\theta})\right|\dd s .
\]
The first term is integrable in \(\theta\) even if some \(v_j\)
has a pole on the unit circle. Taking means and using
\(\dd A=s\,\dd s\,\dd\theta\), we have
\begin{equation}\label{eq:upper}
 m(e^x,v_0)\le C_{12}+\frac{C_{11}}{2\pi}I(x)=o(Y(x))
\end{equation}
by \eqref{eq:Ismall}. It follows from \eqref{eq:lower} that
\(N(e^x,f)=o(Y(x))\). Dividing \eqref{eq:count} by \(Y(x)\)
would now give \(1\le o(1)\) in density. This is impossible.
Thus \eqref{eq:dist} cannot hold. This proves \eqref{eq:disks}.
The convention concerning limits in density is no longer needed.

\step{The limiting system.}
The two cases give the same conclusion \eqref{eq:disks}.
We now use it together with \eqref{eq:phi}.
On each disk write \(z=z_n+s_nw\). For each of the \(n\) solutions
\(g\) put
\[
            x_i(w)=\frac{g^{(i)}(z)}{f^{(i)}(z)}\qquad(0\le i\le k).
\]
All these vectors converge uniformly to \(\mathbf e=(1,\ldots,1)\)
on \(|w|\le 2n\) as \(n\to\infty\).
We have \(G(x)=\prod x_i^{n_i}=1\). Differentiation in \(w\) gives
\begin{equation}\label{eq:scaled}
 \dot x_i=s_n\frac{f^{(i+1)}(z)}{f^{(i)}(z)}(x_{i+1}-x_i)
 \quad(i<k),\qquad
 \dot x_k=-\frac{x_k}{n_k}\sum_{i<k}n_i\frac{\dot x_i}{x_i}.
\end{equation}
For \(n_i>0\) replace \(1/x_i\) by \(G/x_i\).
This gives a polynomial system. By \eqref{eq:disks}, its coefficients
converge to those of the polynomial vector field
\[
 V_i=x_{i+1}-x_i\quad (i<k),\qquad
 V_k=-\frac{x_k}{n_k}\sum_{i<k,\,n_i>0}n_i(G/x_i)V_i .
\]
In particular \(V(\mathbf e)=0\). The vectors are distinct at
every point by uniqueness for holomorphic systems
\cite[Sec.~1.3.2]{Steinmetz}. Otherwise two solutions would agree
on the disk and hence in the plane.

We next seek a single nonzero polynomial \(\Phi_*\) in
\(x_0,\ldots,x_{d_1}\) such that the common zeros of \(G-1\)
and \(V^h\Phi_*\), \(h\ge0\), accumulate at \(\mathbf e\).
The solution vectors coalesce at \(\mathbf e\), so we normalize
the matrices of monomial values before passing to the limit.

Put \(y=x-\mathbf e\). For \(1\le d<n\), let \(x^{[1]},\ldots,x^{[d+1]}\)
be the first \(d+1\) solution vectors at stage \(n\), and put
\(y^{[j]}=x^{[j]}-\mathbf e\). Form the \(N_d\times(d+1)\) matrix
\[
 W_{n,d}=\bigl((y^{[j]})^\beta\bigr)_{|\beta|\le d,\,1\le j\le d+1},
 \qquad N_d=C^{d}_{k+1+d}.
\]
At each \(w\), choose a linear form taking distinct values
\(t_1,\ldots,t_{d+1}\) at the \(y^{[j]}\). Its powers of degrees
\(0,\ldots,d\) yield a Vandermonde matrix by taking linear
combinations of the rows. Hence \(W_{n,d}\) has rank \(d+1\).

Write \(b_d(U)\) for the row of Taylor coefficients of \(U\) at
\(\mathbf e\) through degree \(d\), in the same monomial order.
For any \(i_1,\ldots,i_{d+1}\in\{0,\ldots,k\}\), the product
\[
 \prod_{j=1}^{d+1}(y_{i_j}-y_{i_j}^{[j]})
\]
vanishes at all \(d+1\) vectors. Expanding it expresses the values
of \(y_{i_1}\cdots y_{i_{d+1}}\) in terms of lower degree rows
with holomorphic coefficients tending to zero. Repeating this
reduction, we obtain for every fixed polynomial \(U\)
\[
 \bigl(U(x^{[1]}),\ldots,U(x^{[d+1]})\bigr)
 =\bigl(b_d(U)+o(1)\bigr)W_{n,d},
\]
locally uniformly in \(w\) for fixed \(d\).

Differentiate the rows of \(W_{n,d}\) using \eqref{eq:scaled}
and reduce the resulting monomials as above. We obtain
\(W_{n,d}'=S_{n,d}(w)W_{n,d}\), where
\(S_{n,d}\) converges locally uniformly to the constant matrix
\(S_d\) with rows \(b_d(V(y^\beta))\). Here \(V\) also denotes
differentiation along the limiting field. Since \(V(\mathbf e)=0\),
terms of degree greater than \(d\) cannot contribute to lower
degrees under \(V\). Thus \(b_d(VU)=b_d(U)S_d\).

Choose a constant invertible matrix \(C_{n,d}\) so that
\(W_{n,d}(0)C_{n,d}\) has orthonormal columns. By compactness
and a diagonal argument, we can pass to a single subsequence
along which \(W_{n,d}(0)C_{n,d}\to B_d\) for every fixed \(d\ge1\).
The columns of \(B_d\) are again orthonormal. Continuous dependence
for linear systems gives, locally uniformly on \(\CC\),
\[
 W_{n,d}(w)C_{n,d}\longrightarrow Y_d(w):=e^{wS_d}B_d,
 \qquad \operatorname{rank}Y_d(w)=d+1.
\]
For every fixed polynomial \(U\), the reduction formula now gives
\[
 \mathcal E_{n,d}(U):=\bigl(U(x^{[1]}),\ldots,U(x^{[d+1]})\bigr)C_{n,d}
 \longrightarrow b_d(U)Y_d(w).
\]
Indeed, the error is \(o(1)W_{n,d}C_{n,d}\), so no bound on
\(C_{n,d}\) alone is needed. In particular,
\(b_d(p(G-1))Y_d(w)=0\) for every polynomial \(p\).

We now construct a relation common to all \(d\). Let \(\mathcal P\)
be the space of polynomials in \(x_0,\ldots,x_{d_1}\) of degree
at most the total degree of \(\Phi\) in its last \(d_1+1\) variables.
Write \(L=\dim\mathcal P\). In a fixed monomial basis, consider the
linear system for the coefficients of \(U\in\mathcal P\)
\begin{equation}\label{eq:common-system}
 b_d(pU)Y_d(w)=0
 \qquad(d\ge1,\ p\text{ a monomial in }y).
\end{equation}
Its matrix has infinitely many rows but only \(L\) columns.
We claim that every minor of order \(L\) vanishes identically.

Indeed, fix \(L\) rows, possibly from different degrees \(d\).
For \(n\) larger than all these degrees, replace each selected
equation by the corresponding component of \(\mathcal E_{n,d}(pU)=0\).
These equations have a common nonzero solution over the field of
meromorphic functions of \(w\), namely
\[
 U_n(w,x)=\Phi\bigl(z,f(z)x_0,\ldots,f^{(d_1)}(z)x_{d_1}\bigr),
 \qquad z=z_n+s_nw.
\]
Indeed, the diagonal substitution is invertible over this field,
since none of the \(f^{(i)}\) vanishes identically. Moreover,
All \(n\) functions used on each disk solve \eqref{eq:main}.
Thus \eqref{eq:phi} shows that \(U_n\) vanishes at all \(n\) vectors.
Thus the determinant vanishes identically for all sufficiently
large \(n\). Its entries converge locally uniformly by the formula
for \(\mathcal E_{n,d}\) applied to \(p\) times each basis monomial.
Passing to the limit proves the claim. This argument requires
no convergence of the coefficients of \(U_n\).

By the Jordan form of \(S_d\), every entry of the system is an
exponential polynomial in \(w\). Let \(\ell<L\) be the largest
order of a minor that does not vanish identically. Such a minor
exists since the column for \(U=1\) contains all entries of \(Y_1\).
Adjoin one more column to the chosen minor on the same \(\ell\)
rows. On these \(\ell+1\) columns take the signed maximal minors of
the resulting rectangular matrix, and put zero elsewhere. One
component is the chosen minor up to sign. Pairing this vector with
any row gives zero by expansion of a determinant of order \(\ell+1\).
We thus obtain a single solution of \eqref{eq:common-system}
valid for every \(d\),
\[
 \Psi(w,x)=\sum_{\lambda\in\Lambda}e^{\lambda w}P_\lambda(w,x),
\]
where \(\Lambda\) is finite and each \(P_\lambda\) is a nonzero
polynomial in \(w\) with coefficients in \(\mathcal P\).

Choose a ray on which the real parts of the \(\lambda w\) are
distinct, and let \(\lambda_0\) give the largest one. Let \(a\)
be the degree of \(P_{\lambda_0}\) in \(w\) and let \(\Phi_*(x)\ne0\)
be its leading coefficient. Then
\[
 Q(w,x)=w^{-a}e^{-\lambda_0w}\Psi(w,x)
\]
still satisfies \eqref{eq:common-system} for \(w\ne0\).
As \(w\) tends to infinity along the ray, \(Q(w+t,x)\to\Phi_*(x)\)
coefficientwise, locally uniformly in \(t\), since all other
exponentials decay after normalization. By Cauchy's formula all
positive order derivatives of the coefficients of \(Q\) tend to zero.

For any polynomial \(U\) in \(x_0,\ldots,x_k\) with meromorphic
coefficients in \(w\), put \(\mathcal DU=U'+V(U)\), where the
prime differentiates only the coefficients. We claim that
\[
 b_d(p\mathcal D^hQ)Y_d=0
 \qquad(d\ge1,\ h\ge0,\ p\in\CC[x_0,\ldots,x_k]).
\]
For \(h=0\) this follows from \eqref{eq:common-system} by linearity.
For the induction step put \(U=\mathcal D^hQ\). Using
\(Y_d'=S_dY_d\) and \(b_d(VU)=b_d(U)S_d\), we obtain
\[
 0=\bigl(b_d(pU)Y_d\bigr)'
  =b_d(V(p)U)Y_d+b_d(p\mathcal DU)Y_d.
\]
The first term on the right vanishes by the induction hypothesis
with multiplier \(V(p)\). This proves the claim without requiring
\(\mathcal D^hQ\) to belong to \(\mathcal P\).
Since coefficient differentiation commutes with \(V\), we have
\(\mathcal D^hQ\to V^h\Phi_*\) coefficientwise along the chosen ray.

Fix \(d\). The rows \(b_d(p(G-1))\) and \(b_d(p\mathcal D^hQ)\)
all annihilate \(Y_d(w)\), so their rank is at most \(N_d-d-1\).
Every minor of order \(N_d-d\) therefore vanishes. Passing to the
limit in each such minor gives the same rank bound for the rows
\(b_d(p(G-1))\) and \(b_d(pV^h\Phi_*)\).

Let \(\mathfrak m_{\mathbf e}\) be the maximal ideal of the local
ring \(\mathcal O_{\mathbf e}\) of holomorphic germs, and let \(I\)
be the ideal generated by \(G-1,V^h\Phi_*\), \(h\ge0\). The limiting rows
span \(b_d(I)\), since each multiplier can be replaced by its
Taylor polynomial through degree \(d\). Hence
\[
 \dim_{\CC}\bigl(\mathcal O_{\mathbf e}/(I+\mathfrak m_{\mathbf e}^{d+1})\bigr)
 =N_d-\dim_{\CC} b_d(I)\ge d+1.
\]
The ideal \(I\) is independent of \(d\), so it has infinite
codimension. In particular \(I\) is proper and all its generators
vanish at \(\mathbf e\).
By the Hilbert basis theorem, finitely many of the polynomials
\(G-1,V^h\Phi_*\) generate their ideal in \(\CC[x_0,\ldots,x_k]\)
and hence also in the local ring. If \(\mathbf e\) were an
isolated common zero, Lemma~\ref{lem:isolated} would give finite
codimension. Thus the common zeros accumulate at
\(\mathbf e\). Equilibria on \(G=1\) satisfy \(x_i=x_0,\ x_0^q=1\).
By Cauchy's existence theorem, \(\dot x=V(x)\) has a local
holomorphic solution through a nearby common zero off this finite set.
Then \(G=1\) since \(V(G)=(1-G)\sum_{i<k,\,n_i>0}n_i(G/x_i)V_i\).
Also \(\Phi_*(x)=0\) by Taylor's formula.
With \(D=\dd/\dd w\), \(x_i=(D+1)^i x_0\). Thus \(x_0\) is nonconstant.
By the binomial formula, \(x_i=\sum_{j=0}^iC^j_i D^j x_0\).
For \(0\le i\le d_1\), the coefficient of \(D^j x_0\) is zero if
\(j>i\). The determinant is therefore
\[
 \begin{vmatrix}
 1&0&0&\cdots&0\\
 1&1&0&\cdots&0\\
 1&2&1&\cdots&0\\
 \vdots&\vdots&\vdots&\ddots&\vdots\\
 1&C^1_{d_1}&C^2_{d_1}&\cdots&1
 \end{vmatrix}
 =\prod_{i=0}^{d_1}C^i_i=1 .
\]
Thus the change of variables is invertible. Hence \(\Phi_*\) gives
a nonzero relation among \(x_0,\ldots,D^{d_1} x_0\).
Since \(x_0\) is nonconstant, \(d_1\ge1\). Each \(x_i\) belongs
to the field generated by \(x_0\) and its derivatives over \(\CC\).
Applying Lemma~\ref{lem:trdeg} with \(\mathcal L=\CC\), \(y=x_0\)
and \(m=d_1\), we obtain
\begin{equation}\label{aut:dimension}
 1\le m=\operatorname{trdeg}_{\CC}\CC(x_0,\ldots,x_k)\le d_1\le r-1 .
\end{equation}
Since \(x_k=(D+1)x_r\) and \(G=1\), we have \(x_r\not\equiv0\).
If \(\tau=x_k/x_r\) were constant, \(g=e^w x_0\) would satisfy
\(g^{(i)}=e^w x_i\), so \(g^{(k)}=\tau g^{(r)}\).
Then \(g^{(r)}=c_*e^{\tau w}\) for some constant \(c_*\).
Thus \(g\) extends to an entire function.
By \(G=1\), both \(g,e^w\) solve \eqref{eq:main} with \(H=e^{qw}\).
Their quotient \(x_0\) contradicts the zero-free case.

Adjoin independent variables \(Z,s\) with \(DZ=1,\ Ds=s/n_k\).
Put \(T=s^q,\ \sigma=q/n_k>1\), so \(DT=\sigma T\).
For \(DX=0\) set
\[
 P(X)=s^{n_k}\sum_{i=0}^r x_i\frac{(X-Z)^i}{i!},\qquad
 A=\frac{(X-Z)^r}{r!},\qquad B=s^{n_k}x_k .
\]
As \(D(s^{n_k}x_i)=s^{n_k}x_{i+1}\) for \(i<k\), consecutive terms
cancel. Thus \(DP=BA\). Differentiating in \(X\) gives
\(P^{(i)}(Z)=s^{n_k}x_i\) for \(0\le i\le r\). Hence
\[
 B=\tau P^{(r)}(Z),\qquad
 T^{n_k}=B^{n_k}\prod_{i=0}^r P^{(i)}(Z)^{n_i}.
\]
These identities recover \(s,x\) algebraically from \(Z,\tau,P\).
Since \(Z,\tau\) are independent, the coefficients of \(P\) have
transcendence degree \((m+2)-2=m\) over \(\CC(Z,\tau)\).

Adjoin \(\lambda_1,\ldots,\lambda_m\) independent over the whole
field, with \(D\lambda_j=0\). Put \(\pi_j U=U(\lambda_j)\),
\(u=\pi P=(\pi_j P)_{j=1}^m\). Each pair \(\lambda_j,u_j\) adds
two independent elements. Indeed, after \(j-1\) pairs the coefficients
still have transcendence degree \(m-j+1\). A relation
\(R(\lambda_j,u_j)=0\) over the preceding field gives \(R(X,P(X))\equiv0\).
Choose distinct constants \(a_0,\ldots,a_r\) for which none of
the polynomials \(R(a_i,Y)\) vanishes identically in \(Y\).
Then each \(P(a_i)\) is algebraic over the preceding field.
The system for the coefficients of \(P\) has determinant
\[
 \begin{vmatrix}
 1&a_0&\cdots&a_0^r\\
 1&a_1&\cdots&a_1^r\\
 \vdots&\vdots&\ddots&\vdots\\
 1&a_r&\cdots&a_r^r
 \end{vmatrix}
 =\prod_{0\le i<j\le r}(a_j-a_i)\ne0 .
\]
Thus all coefficients would be algebraic, contrary to \(m-j+1>0\).

Thus \(s,x\) are algebraic over \(\CC(Z,\lambda,u,\tau)\).
Clear denominators in the minimal polynomials of \(s,x_0,\ldots,x_k\).
Their leading coefficients and discriminants are nonzero polynomials
in \(\tau\) over \(\CC[Z,\lambda,u]\). Choose a small polydisk about
a general point of the \((Z,\lambda,u)\)-space so that the lowest
nonzero coefficient in \(\tau\) of each of these polynomials is
nonvanishing on its closure. Thus the leading coefficients and
discriminants never vanish on the product of the polydisk with
\(0<|\tau|<\epsilon\) for sufficiently small \(\epsilon>0\).

At a point of this product, embed the base field into the field of
meromorphic germs. By Lemma~\ref{lem:embedding} this embedding
extends to the field generated by \(s,x_0,\ldots,x_k\) with values
in an algebraic closure of the germ field. All roots of the minimal
polynomials are already holomorphic germs by the implicit function
theorem. Thus the embedding selects compatible local branches.

The simple roots form finite coverings of the product. By the
monodromy theorem, continuation around a loop depends only on
its homotopy class. A single turn about \(\tau=0\) generates the
fundamental group and permutes finitely many roots. If \(e\) is
the order of this permutation, the substitution \(\tau=\xi^e\)
makes all the branches single valued. Cauchy's root bound gives
at most polynomial growth in \(1/|\xi|\), so the branches have
at most poles at \(\xi=0\).

If \(P\) has a pole, divide by a coefficient of largest pole order
and set \(\xi=0\). Since \(\pi P=u\), the nonzero polynomial obtained
vanishes at all \(\lambda_j\). These independent roots are algebraic
over its coefficients. Thus \(m\) coefficients are independent over
\(\CC(Z)\). The original ratios and \(\tau\) are then independent.
In any relation cancel the lowest power of \(\tau\) and set \(\xi=0\).
Yet \(s^{n_k}\) cancels, so all \(m+1\) lie in \(\CC(Z,x_0,\ldots,x_k)\),
contrary to \eqref{aut:dimension}.

Hence \(P\) is holomorphic at \(\xi=0\).
Since \(B=\tau P^{(r)}(Z)\), \(B\) vanishes there.
The product identity shows that \(T\) also vanishes there.
Let \(m_3\ge1\) be the multiplicity of this zero of \(T\) for general
parameters. Then \(T/\xi^{m_3}\) is holomorphic and nonzero at zero.
Choose a holomorphic branch of the \(m_3\)-th root near zero and put
\[
 \eta=\xi\left(\frac{T}{\xi^{m_3}}\right)^{1/m_3}.
\]
The derivative of \(\eta\) with respect to \(\xi\) is nonzero at zero.
Thus \(\eta\) is a local coordinate. Since \(T=\eta^{m_3}\) and
\(DT=\sigma T\), we have \(D\eta=\sigma\eta/m_3\).
Since \(\eta\) varies with \(\tau\), their relation makes \(\tau,P,B\)
algebraic over \(\CC(Z,\lambda,u,\eta)\). So are their derivatives
by implicit differentiation. Values at zero are algebraic after
cancelling common powers of \(\eta\).

Put \(\delta=\sum_j(\pi_j A)\partial_{u_j}\).
Since \(Du_j=B\pi_j A\), the chain rule gives
\begin{equation}\label{aut:coordinates}
 \left(\partial_Z+\frac{\sigma}{m_3}\eta\partial_\eta\right)P=B(A-\delta P).
\end{equation}
Suppose the first nonzero term of an algebraic germ is \(c\eta^j\),
where \(j>0\). The operator on the left sends this term to
\[
 \left(\frac{\partial c}{\partial Z}+\frac{j\sigma}{m_3}c\right)\eta^j .
\]
If the coefficient vanished, we would have \(c_Z/c=-j\sigma/m_3\).
But a rational logarithmic derivative of an algebraic function is
\(O(1/Z)\) at infinity. Indeed, all conjugates have the same logarithmic
derivative and their product is rational. Thus the lowest power
remains \(\eta^j\). Also \(\delta\) acts only on the coefficients,
so it cannot introduce lower powers.

Put \(P_0=P|_{\eta=0}\). Then \((P_0)_Z=0,\ \pi P_0=u\).
Apply \(\partial_X^r\) to \eqref{aut:coordinates}.
Since \(B=\tau P^{(r)}\) and \(A^{(r)}=1\), we get
\[
 \left(\partial_Z+\frac{\sigma}{m_3}\eta\partial_\eta\right)P^{(r)}
 =\tau P^{(r)}\bigl(1-\delta P^{(r)}\bigr).
\]
If \(P^{(r)}\) started with a positive power \(\eta^j\), so would
the left side. The right side would be \(O(\eta^{j+1})\) since
\(\tau\) vanishes at zero. This is impossible. Thus \(\deg P_0=r\).
At zero \(x_{r-1}/x_r\) equals
\(P_0^{(r-1)}(Z)/P_0^{(r)}(Z)\), of slope 1 in \(Z\).
Cancelling the lowest power of \(\tau\) again gives independence
of the ratio and \(\tau\) over \(\CC\). Thus \(m\ge2,\ r\ge3\).

For general \(Z\), \(P_0^{(i)}(Z)\ne0\) for \(0\le i\le r\).
Thus \(B=T F(P)\) for a local holomorphic root
\(F(P)^{n_k}=\prod_{i=0}^r P^{(i)}(Z)^{-n_i}\).
Rotate \(\eta\) to \(\omega\eta\) with \(\omega^{m_3}=1\).
If \(P\) changes at order \(j>0\), so does the left side of
\eqref{aut:coordinates}. The right side changes by \(O(\eta^{j+m_3})\)
since \(F\) is holomorphic and \(T=\eta^{m_3}\) is fixed.
This contradiction proves that \(P,B\) are holomorphic in \(T\).

For \(j=1,2\), \(P_j=[T^j]P,\ B_j=[T^j]B\) are algebraic by
evaluating the derivatives of order \(j m_3\) in \(\eta\) at zero.
Divide the product by \(T^{n_k}\). Its value and logarithmic
derivative at zero give
\begin{equation}\label{aut:product}
 B_1^{n_k}\prod_{i=0}^r P_0^{(i)}(Z)^{n_i}=1,\qquad
 \frac{B_2}{B_1}=-\frac1{n_k}\sum_{i=0}^r n_i
                         \frac{P_1^{(i)}(Z)}{P_0^{(i)}(Z)} .
\end{equation}
Comparing \(T,T^2\) in \eqref{aut:coordinates} with \(\eta\partial_\eta=m_3 T\partial_T\) gives
\begin{equation}\label{aut:orders}
 \begin{aligned}
 (\partial_Z+\sigma)P_1&=B_1(A-\delta P_0),\\
 (\partial_Z+2\sigma)P_2&=B_2(A-\delta P_0)-B_1\delta P_1 .
 \end{aligned}
\end{equation}

Fix general \(\lambda,u\). Put \(Y=\sigma r!P_1/B_1\).
By \eqref{aut:product} and \eqref{aut:orders}, with \(B_1'=\partial_Z B_1\),
\begin{equation}\label{aut:test}
 Y+\frac{Y_Z-bY}{\sigma}=(X-Z)^r-r!\delta P_0,\qquad
 b=-\frac{B_1'}{B_1}=\frac1{n_k}\sum_{i=0}^r n_i
 \frac{P_0^{(i+1)}(Z)}{P_0^{(i)}(Z)} .
\end{equation}
The right side is polynomial in \(Z\) since \(\pi_j A=(\lambda_j-Z)^r/r!\).
Each coefficient of \(Y\) in \(X\) is rational in \(Z\). Otherwise
two conjugates differ by \(g\ne0\) with \(g'/g=b-\sigma\).
This rational function tends to \(-\sigma\ne0\) at infinity,
which is impossible by the logarithmic derivative argument above.

By \eqref{aut:test}, all poles of \(b\) are simple with positive residues.
Suppose a coefficient of \(Y\) has a pole of order \(m_4>0\) at \(c\).
Write its leading term as \(a_{-m_4}(Z-c)^{-m_4}\), where \(a_{-m_4}\ne0\).
Near \(c\) write \(b(Z)=\rho/(Z-c)+O(1)\), with \(\rho=0\)
if \(b\) is regular at \(c\). In the corresponding coefficient on the
left of \eqref{aut:test}, the leading term is
\[
 -\frac{(m_4+\rho)a_{-m_4}}{\sigma}(Z-c)^{-m_4-1}.
\]
Since \(m_4+\rho>0\), this term cannot vanish. The right side is
polynomial, a contradiction. Thus each coefficient of \(Y\) is
polynomial in \(Z\). Its degree is at most \(r\) since \(b=O(1/Z)\).
Only \(bY\) could have a pole on the left. Hence all coefficients
of \(Y\) vanish at each pole of \(b\). This includes every zero of
\(P_0\) since \(n_0>0\).

Let \(l\) count the distinct zeros of \(P_0\). The coefficients
of \(Y\) span a space of dimension at most \(r+1-l\).
The same holds on the left by linearity. Those of \(\delta P_0\)
lie in the span of the \(m\) functions \(\pi_j A\).
Those of \((X-Z)^r\) are independent. Thus \(r+1\le r+1-l+m\),
so \(l\le m<r\).

Take a multiple zero \(c_0\). At general parameters the roots vary
holomorphically by the implicit function theorem applied to the
square-free part.
Thus \((\partial_{u_j}P_0)(c_0)=-P_0'(c_0)\partial_{u_j}c_0=0\).
For \(v=Z-c_0,\ y(v)=(-1)^rY(c_0,Z)\) we get
\(y+(y'-by)/\sigma=v^r\). Hence \(y\) is monic of degree \(r\).
Make \(\prod_{i=0}^r P_0^{(i)}(c_0+v)^{n_i}\) monic and call it \(G_0\).
Then \(b=G_0'/(n_kG_0)\), so
\begin{equation}\label{aut:roots}
 q(v^r-y)G_0=n_kG_0y'-G_0'y .
\end{equation}
For any monic pair of these degrees, \eqref{aut:roots} makes
\((G_0'/G_0)y\) polynomial. Thus each zero of \(G_0\) is a zero of \(y\).
Choose a zero \(\zeta\) of \(y\) of largest modulus.
Let \(m_5\) be the multiplicity of \(\zeta\) as a zero of \(G_0\).
Take \(m_5=0\) if \(G_0(\zeta)\ne0\). Near \(\zeta\) we have
\[
 \frac{G_0'(v)}{G_0(v)}=\frac{m_5}{v-\zeta}+O(1),\qquad
 y(v)=y'(\zeta)(v-\zeta)+O((v-\zeta)^2).
\]
Divide \eqref{aut:roots} by \(G_0\) and let \(v\) tend to \(\zeta\).
This gives
\[
 q\zeta^r=n_k y'(\zeta)-m_5 y'(\zeta)=(n_k-m_5)y'(\zeta).
\]
The monic polynomial \(y(v)/(v-\zeta)\) has degree \(r-1\).
At \(v=\zeta\) its value is \(y'(\zeta)\), and each linear factor
has modulus at most \(2|\zeta|\). Hence
\[
 q|\zeta|^r\le(n_k+\deg G_0)(2|\zeta|)^{r-1}.
\]
All roots and coefficients are bounded. The coefficient equations
define a compact analytic set, which is finite by the consequence
of Lemma~\ref{lem:remmert}.
Since \(n_0>0\), the monic form of \(P_0(c_0+v)\) divides \(G_0\).
It takes finitely many values, so is locally constant.

Let \(\mu\) be the mean of the roots with multiplicity.
Then \(P_0(X)=aQ(X-\mu)/r!\) for fixed monic \(Q\).
For fixed \(\lambda\), the right side of \(u=\pi P_0\) depends only
on \(a,\mu\). Differentiate with respect to \(u\). The left side has
rank \(m\). By the chain rule the right side has rank at most two.
Since \(m\ge2\), we have \(m=2\). Set \(t=Z-\mu\) and write
\[
 Q(X)=\sum_{j=0}^rC^j_r q_j X^{r-j},\qquad
 Y(X+\mu,Z)=\sum_{j=0}^rC^j_r Y_j(t)X^{r-j}.
\]
Here \(q_0=1,\ q_1=0\). Each nonconstant \(Q^{(i)}\) lacks the term
below its leading one. Thus \(b=p/t+O(t^{-3})\) at infinity with
\(p=\sum_{i=0}^r(r-i)n_i/n_k>0\). Apply \(\delta\) before shifting \(X\).
By \eqref{aut:test}, with \(q_{-1}=0\),
\[
 Y_j+(Y_j'-bY_j)/\sigma=(-t)^j-q_j\delta a+jq_{j-1}a\delta\mu .
\]
For \(Y_2-q_2Y_0\) and \(-Y_3+q_3Y_0+3q_2Y_1\) the right sides
reduce to \(t^2-q_2\) and \(t^3-3q_2t+q_3\), respectively.
Both combinations vanish at the roots of \(Q\).
They are monic of degrees two and three since \(b=O(1/t)\).
Subtract a multiple of the quadratic to get \(t^3+\alpha t+\beta\).
Neither its derivative nor its product with \(b\) has a linear term
at infinity. Thus \(\alpha=-3q_2\).

Every root of \(Q\) is a root of the quadratic. Thus \(Q\) has at
most two distinct roots. Suppose it has two, \(z,w\), of multiplicities
\(m_6,m_7\), respectively. Since \(q_1=0\), we have
\[
 m_6+m_7=r,\qquad m_6 z+m_7 w=0 .
\]
Neither root is zero. Thus \(z/w=-m_7/m_6<0\).
By the coefficient of \(X^{r-2}\) in \(Q\),
\[
 \begin{aligned}
 r(r-1)q_2
 &=(m_6 z+m_7 w)^2-(m_6 z^2+m_7 w^2)\\
 &=-(z+w)(m_6 z+m_7 w)+(m_6+m_7)zw=rzw .
 \end{aligned}
\]
Subtract the two equations for the cubic at \(z\) and \(w\).
Divide by \(z-w\). This gives \(z^2+zw+w^2=3q_2\).
Divide by \(zw\) and use \(q_2=zw/(r-1)\). We get
\[
 \frac{3}{r-1}=\frac zw+1+\frac wz
 =1-\frac{m_7}{m_6}-\frac{m_6}{m_7}
 =-1-\frac{(m_6-m_7)^2}{m_6m_7}\le-1 .
\]
This contradicts \(r\ge3\). Thus \(Q\) has only one distinct root.
Since \(q_1=0\), this root is zero. Hence \(Q=X^r\).

Now \(b=p/t\). Insert \(Y_2=t^2+c_1t\) into
\(Y_2'+(\sigma-p/t)Y_2=\sigma t^2\). Then
\(\sigma c_1=p-2,\ (1-p)c_1=0\), so \(p=1\) or \(2\).
By \eqref{aut:product}, \(B_1=ct^{-p}\) with
\(c^{n_k}=a^{n_k-q}\prod_{i=0}^r((r-i)!)^{n_i}\).
Thus \(\delta c/c=(1-\sigma)\delta a/a\).

Put \(F_j=j!P_1^{(r-j)}(\mu)/c=Y_j/(\sigma t^p)\).
For \(j\ge2\), \(F_j'+\sigma F_j=(-1)^jt^{j-p}\).
The homogeneous solutions are multiples of \(e^{-\sigma t}\).
Differentiation verifies the unique rational solution
\begin{equation}\label{aut:Aj}
 F_j=\frac{(-1)^p(j-p)!}{\sigma^{j-p+1}}
         \sum_{h=0}^{j-p}\frac{(-\sigma t)^h}{h!},\qquad
 F_3'=-(3-p)F_2 .
\end{equation}

We now determine \(F_0,F_1\) from \(\pi P_1=0\).
Expand \(P_1\) at \(\mu\) and divide by \(c\). For \(i=1,2\),
\[
 \frac{F_0}{r!}(\lambda_i-\mu)^r
 +\frac{F_1}{(r-1)!}(\lambda_i-\mu)^{r-1}
 =-\sum_{j=2}^r\frac{F_j(t)\,(\lambda_i-\mu)^{r-j}}{j!(r-j)!}.
\]
The determinant for the unknowns \(F_0/r!\) and \(F_1/(r-1)!\) is
\[
 \begin{vmatrix}
 (\lambda_1-\mu)^r & (\lambda_1-\mu)^{r-1}\\
 (\lambda_2-\mu)^r & (\lambda_2-\mu)^{r-1}
 \end{vmatrix}
 =(\lambda_1-\mu)^{r-1}(\lambda_2-\mu)^{r-1}(\lambda_1-\lambda_2).
\]
This is nonzero. Indeed, \(\lambda_1\ne\lambda_2\), and
\(u_i=a(\lambda_i-\mu)^r/r!\ne0\) for general parameters.
For fixed \(\lambda,u\) the matrix is independent of \(t\).
Thus \(F_0,F_1\) are constant linear combinations of \(F_2,\ldots,F_r\).
Hence \(P_1\) is polynomial in \(t\) and \eqref{aut:orders} gives
\(A-\delta P_0=t^p(\partial_Z+\sigma)P_1/c=O(t^p)\).
The top two coefficients give
\(\delta a=1+O(t^p),\ a\delta\mu=t+O(t^p)\).

Expand \(P_1^{(i)}(Z)\) at \(\mu\) and divide by
\(P_0^{(i)}(Z)=at^{r-i}/(r-i)!\). The ratio is
\((c/a)\sum_{j=0}^{r-i}C^j_{r-i} F_j t^{-j}\).
Hence \eqref{aut:product} gives
\begin{equation}\label{aut:second}
 B_2=-\frac{c^2}a t^{-p}\sum_{j=0}^r w_j F_jt^{-j},\qquad
 w_j=\frac1{n_k}\sum_{i=0}^{r-j} n_iC^j_{r-i}>0 .
\end{equation}
Apply \(\delta\) to \(6P_1^{(r-3)}(\mu)=cF_3(t)\). At fixed \(Z\), \(\delta t=-\delta\mu\).
By \eqref{aut:Aj},
\[
 6(\delta P_1)^{(r-3)}(\mu)
 =(\delta c)F_3-c(\delta\mu)(F_3'+3F_2)
 =(\delta c)F_3-pc(\delta\mu)F_2 .
\]
Apply \(6\partial_X^{r-3}\) at \(X=\mu\) to \eqref{aut:orders}. Since \(A-\delta P_0\) gives \(-t^3\),
\[
 \partial_t\big(6e^{2\sigma t}P_2^{(r-3)}(\mu)\big)
 =e^{2\sigma t}\big[-t^3B_2-B_1((\delta c)F_3-pc(\delta\mu)F_2)\big].
\]
The bracket is rational by \eqref{aut:second}. So is \(P_2^{(r-3)}(\mu)\).
Otherwise two conjugates differ by a nonzero multiple of \(e^{-2\sigma t}\).
Thus the residue is zero. By \eqref{aut:second} and \(\delta c/c=(1-\sigma)\delta a/a\),
the bracket divided by \(c^2/a\) is
\[
 \sum\nolimits_{j=0}^r w_jF_jt^{3-p-j}+(\sigma-1)F_3t^{-p}+pF_2t^{1-p}+O(1).
\]
Since \(p\le2\), the terms \(j=0,1\) are regular at zero. Taking the residue gives
\begin{equation}\label{aut:E}
 0=\sum_{j=2}^r w_jr_j+(\sigma-1)r_3+pr_2,\qquad
 r_j=[t^{j+p-4}]e^{2\sigma t}F_j(t).
\end{equation}
For \(l=j+p-4<0\), \(r_j=0\). Otherwise \(l\le j-p\), so the sum
in \eqref{aut:Aj} agrees with \(e^{-\sigma t}\) through degree \(l\).
Thus \(r_j=F_j(0)\sigma^l/l!\) has sign \((-1)^p\).
Since \(r_3\ne0\) and all weights in \eqref{aut:E} are positive,
this is impossible.
\end{proof}

\section*{Declaration of AI}

The authors proposed the overall approach to the problem. Under their guidance, ChatGPT (OpenAI, GPT-6.1sol, 6.2 sol and 6.3 Astra) assisted in overcoming some key difficulties in the proofs, carrying out calculations, and developing parts of the arguments. The authors have carefully verified all mathematical arguments and take full responsibility for the mathematical content of this work.

\end{document}